%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\usepackage{tikz}
\usepackage{kiwi}
\kiwirunningheads

\definecolor{ink}{HTML}{223847}
\colorlet{openpath}{kiwilink}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\CC}{\mathcal C}
\newcommand{\RR}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\pc}{p_{\mathrm c}}

\kiwititle{The near-critical cluster-size profile}{The two-sided cluster-size profile of near-critical triangular percolation}
\kiwiauthor
\date{January 2, 2027}

\begin{document}
\begin{abstract}
We derive the Fisher--Stauffer scaling form for the number $N_n(p)$
of open clusters of size $n$ per site in triangular site percolation,
using the sharp one-arm asymptotic of a companion manuscript.
The quantity $n^{187/91}N_n(p)$ approaches a strictly positive continuous
function of $(p-1/2)n^{36/91}$ with uniform, polynomially weighted
absolute errors. We obtain local limits for every fixed forward
difference of the point probabilities. At criticality the mass $V$ of
the origin cluster satisfies $\PP(V\ge n)\sim c_V n^{-5/91}$ and
$\PP(V=n)\sim (5/91)c_V n^{-96/91}$. To pass from macroscopic volumes
to individual integers we estimate Fourier cancellation inside open
circuits whose diameters depend on the frequency.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

At what rate does the number of clusters of size exactly $n$ change
as the density of open sites passes through its critical value?
In two dimensions the relevant range of densities shrinks with $n$.
One expects a single function to describe the transition across
that range. Even a scaling limit for the volume of a large cluster
leaves room for pronounced oscillations between successive integers.
Controlling these oscillations is the local problem considered here.

\subsection{Model and results}
Sites of the triangular lattice of unit spacing are independently open
with probability $p$. We write $\CC$ for the open cluster of the origin,
$V=|\CC|$ for its mass and $\pc=1/2$ for the critical probability.
We set $V=0$ at a closed origin and allow $V=\infty$. For $n\ge1$ put
\[
 q_p(n)=\PP_p(V=n),\qquad N_n(p)=q_p(n)/n .
\]
Distributing a unit of weight uniformly over each finite cluster
identifies $N_n(p)$ with the mean number of size-$n$ clusters per site.

The one-arm exponent $a$ and the mass exponent $d$ determine the
critical tail exponent $\zeta$ and the Fisher exponents $\tau,\sigma$,
\[
 a=\frac5{48},\quad d=2-a=\frac{91}{48},\quad
 \zeta=\frac ad=\frac5{91},\quad \tau=2+\zeta=\frac{187}{91},
 \quad \sigma=\frac{3}{4d}=\frac{36}{91}.
\]
Indeed the mass scale at spatial distance $R$ is $R^d$ and the
width of the near-critical window is of order $R^{-3/4}$. At $R=n^{1/d}$
the natural variable is $x_n(p)=(p-\pc)n^\sigma$. The term \emph{two-sided}
refers to the two signs of this variable. In particular we ask about
finite clusters even when an infinite cluster exists.

The proofs in this article assume the critical probability of an
open arm from the origin to Euclidean distance $D$ is asymptotic
to $c_*D^{-a}$ for some $c_*>0$. This is \eqref{eq:source} below,
a consequence of the companion result quoted as Theorem~\ref{thm:arm}. It fixes
the absolute mass scale.
A separate proof in Lean derives the profile from joint crossing
laws. We describe that argument's scope at the end of the paper.
No step below relies on the formal proof.

\begin{theorem}[Two-sided profile]\label{thm:main}
Assume the one-arm asymptotic \eqref{eq:source}. There is a continuous function $F:\RR\to(0,\infty)$, smooth on each
open half-line, such that for every $H\ge0$,
\begin{equation}\label{eq:numbers}
 \lim_{n\to\infty}\sup_{0\le p\le1}
 (1+|x_n(p)|)^H
 \left|n^\tau N_n(p)-F(x_n(p))\right|=0 .
\end{equation}
For each $0<A<\infty$, we also have
\[
 \lim_{n\to\infty}\sup_{|x_n(p)|\le A}
 \left|\frac{n^\tau N_n(p)}{F(x_n(p))}-1\right|=0 .
\]
There is a constant $c_V>0$ with
$\PP_{\pc}(V\ge n)\sim c_V n^{-\zeta}$ and $F(0)=\zeta c_V$.
\end{theorem}

\begin{theorem}[Local differences]\label{thm:diff}
Assume the one-arm asymptotic \eqref{eq:source}. Let $\Delta q_p(n)=q_p(n+1)-q_p(n)$, keeping $p$ fixed.
For every integer $j\ge0$ there is a continuous function $F_j$ on
$\RR$ such that $\sup_x(1+|x|)^H |F_j(x)|<\infty$ and
\begin{equation}\label{eq:differences}
 \lim_{n\to\infty}\sup_{0\le p\le1}(1+|x_n(p)|)^H
 \left|n^{1+\zeta+j}\Delta^j q_p(n)-F_j(x_n(p))\right|=0
\end{equation}
for every $H\ge0$. These functions satisfy
\begin{equation}\label{eq:derivatives}
 F_j(x)=\left.\frac{\partial^j}{\partial v^j}
  \left(v^{-1-\zeta}F(xv^\sigma)\right)\right|_{v=1},
 \qquad F_0=F .
\end{equation}
\end{theorem}

Since $n^\tau N_n(p)=n^{1+\zeta}q_p(n)$, equation~\eqref{eq:numbers}
is the case $j=0$ of~\eqref{eq:differences}. Positivity will require a
separate argument.

\begin{corollary}[Critical amplitudes]\label{cor:critical}
Assume the one-arm asymptotic \eqref{eq:source}. With $(y)_j=\prod_{i=0}^{j-1}(y+i)$ and $(y)_0=1$, for each integer $j\ge0$,
\[
 \PP_{\pc}(V=n)\sim \tfrac5{91}c_V n^{-96/91},\qquad
 (-1)^j\Delta^j\PP_{\pc}(V\ge n)\sim c_V(\zeta)_j n^{-\zeta-j}.
\]
\end{corollary}
\begin{proof}
At zero, \eqref{eq:derivatives} gives $F_j(0)=(-1)^j(1+\zeta)_j\zeta c_V$.
The case $j=0$ of~\eqref{eq:differences} gives the point mass.
The tail statement follows from Theorem~\ref{thm:main} when $j=0$ and
from $\Delta\PP_{\pc}(V\ge n)=-q_{\pc}(n)$ and \eqref{eq:differences} otherwise.
\end{proof}

\subsection{The scaling prediction}
Stauffer \cite[\S3.1.1, equation (15)]{Stauffer} traces the cluster
scaling ansatz to \cite{Stauffer75}, as a generalization of Fisher's
droplet model \cite{Fisher}. For an account of this scaling theory
see Stauffer and Aharony \cite{StaufferBook}. In the convention of
\cite[equation (1)]{Ziff} the leading form is
$A_0 n^{-\tau} f(B_0 x_n(p))$, with two lattice-dependent constants
$A_0,B_0>0$ and $f(0)=1$. Thus $A_0=F(0)$ and $f(z)=F(z/B_0)/F(0)$.
The prediction also concerns universality of $f$ after fixing the metric
factors. The present results concern only the triangular lattice.
They leave open even the differentiability of $F$ at zero, as well
as the order of corrections to scaling.
The weighted estimate allows an error large compared with $F(x)$ as
$|x|\to\infty$.

\subsection{Previous results}
Write $\pi_1(R)$ for the critical probability of an open arm from the
origin to distance $R$ and $\pi_4(R)$ for the probability of four
alternating arms to that scale. Kesten's scaling relations
\cite{KestenScale} and their near-critical development \cite{Nolin}
relate the characteristic length $L=L(p)$ to the number of potential
pivotal sites via $|p-\pc|L^2\pi_4(L)\asymp1$.
Smirnov's conformal invariance theorem \cite{Smirnov} underlies the
determination of the triangular-lattice exponents. Lawler, Schramm
and Werner \cite{LSW} obtained $\pi_1(R)=R^{-5/48+o(1)}$.
The four-arm exponent $5/4$ of Smirnov and Werner \cite{SW}
gives the spatial window exponent $2-5/4=3/4$ and the correlation
length exponent $4/3$.

Kesten~\cite{KestenCritical} had already related the radius and
volume of a critical cluster in two dimensions.
The critical hyperscaling estimates of Borgs, Chayes, Kesten and
Spencer \cite{BCKS,BCKS2} compare the probability of mass at least
$R^2\pi_1(R)$ with $\pi_1(R)$. This gives the exponent
$\PP_{\pc}(V\ge n)=n^{-5/91+o(1)}$. Such a comparison permits a
slowly varying factor in the tail. Even an exact tail equivalent
would control intervals of fixed relative length more directly than
the increment at a single integer.

A different measure of size is the area enclosed by the outer
boundary. Cardy and Ziff~\cite{CardyZiff} predicted that at criticality
the number of clusters per unit area enclosing more than $A$ is
asymptotic to $1/(8\sqrt{3}\,\pi A)$. Pei~\cite{PeiArea} proved this
on the triangular lattice. The enclosed area does not determine the
number of sites in the cluster.

A continuum volume distribution can describe mass intervals while
losing the spacing of individual atoms. Garban, Pete and Schramm
\cite[\S5.1]{GPS} constructed the critical cluster measure by
normalizing counting measure at mesh $h$ by the mass scale
$h^{-2}\pi_1(1/h)$. Camia, Conijn and Kiss \cite{CCK} treated
ensembles of clusters with their measures, including the largest
cluster in a domain. Volume fluctuations of the largest cluster
and gaps between large clusters have been studied in
\cite{Largest,VC,Kiss}. We adapt the method of van den Berg and
Conijn \cite{VC} to isolate independent contributions to mass at
many spatial scales.

For the geometry, the full critical scaling limit of Camia and
Newman \cite{CN} and the near-critical picture of Camia, Fontes
and Newman \cite{CFN} precede the construction of the near-critical
process in the quad-crossing topology by Garban, Pete and Schramm
\cite{GPSnear}. Related results concern interface asymmetry
\cite{NW}, macroscopic connectivity \cite{Yao} and loop ensembles
\cite{YaoLoops}. We use the quad-crossing process to pass to limits
of connections among finitely many marked regions. Turning these
connections into point probabilities of volumes will require separate
estimates on lattice-scale cancellation.

\subsection{The one-arm input}\label{sec:normal}
At criticality the exponent and the ratio limits
\cite[\S5.1]{GPS}, \cite[Lemma 2.6]{VBKN}
give regular variation. Camia \cite[Theorem 2.1]{Gaskets} obtains
a conformal-radius profile after normalization by a lattice one-arm
probability. Schramm \cite[Problem 3.1]{Schramm} asked for estimates
sharp up to multiplicative constants. The planar one-arm case lies
outside the scope of the sharp arm estimates of Du, Gao, Li and
Zhuang \cite[Remark 1.6(1)]{DGLZ}. The companion manuscript~\cite{OneArm} supplies a limiting
prefactor uniformly over the domains below. The proofs of this law and of the
cluster-size profile appeared in my repository on 14 December 2026.
Damböck~\cite{Dambock} subsequently stated a power-error asymptotic
for round annuli, including a single-site version for one arm. Shen~\cite{Shen} gives two-sided bounds by radial exploration.

\begin{inputthm}[Companion one-arm law {\cite[Theorem 1.1]{OneArm}}]\label{thm:arm}
Let $U$ be the interior of a finite edge-connected union of hexagonal
tiles without holes, containing zero. Write $D$ for its conformal
radius at zero in unit lattice spacing.
The probability at criticality of an open path in $U$ from the origin to
a tile sharing an edge with the exterior, including both endpoints, is
$c_*D^{-a}(1+O(D^{-\eta}))$ as $D\to\infty$, uniformly in $U$, for
constants $c_*,\eta>0$.
\end{inputthm}

The only part we need is the Euclidean asymptotic
\cite[Corollary 1.2]{OneArm}. For some $c_*>0$, with $|\cdot|$
the Euclidean norm,
\begin{equation}\label{eq:source}
 \PP_{\pc}(0\leftrightarrow\{|z|\ge D\})\sim c_*D^{-a}\qquad(D\to\infty).
\end{equation}
Indeed, the origin component of the lattice disk has its rim within
bounded distance of the Euclidean circle. Applying Theorem~\ref{thm:arm}
to disks with radii $D\pm O(1)$ sandwiches the event in
\eqref{eq:source}, with conformal radii $D+O(1)$.
Here $c_*$ includes the probability that the origin is open.
A multiplicative change in the mass scale changes the argument of
the profile. This is where the absolute normalization, beyond the
known ratios, enters the proof.

\subsection{Strategy of the proof}
On the spatial scale $R$ we take $p=\pc+\lambda_R R^{-3/4}$
with $\lambda_R\to\lambda$. We first identify a measure, then its
density, then the sign of that density.
\begin{enumerate}
\item Sections~\ref{sec:inputs} and~\ref{sec:moments} establish
vague convergence of $R^a\PP_p(V/R^d\in dv,\ 0<V<\infty)$ on
$(0,\infty)$. We first exclude clusters reaching a large distance.
This makes the moments accessible by conditioning on short open
arms at marked sites. Coupling their outer connections reduces the
limit to events in the quad-crossing space. We remove the cutoff
only for finite clusters, a distinction needed above criticality.
\item In Section~\ref{sec:fourier}, on each dyadic radius shell of scale
$r$ we obtain Fourier decay $\exp(-cr|\theta|^{1/d})$ after factoring
out the arm cost. A circuit of diameter $t$ can change the mass by
order $t^d$. Choosing $t$ of order $|\theta|^{-1/d}$ gives a phase
change of order one. There are typically at least $cr/t$ disjoint
opportunities for such a change.
\item In Section~\ref{sec:window} inversion bounds all forward differences.
Interpolation with mass tails suppresses the contribution of small
radius shells to a large volume. Compactness identifies a smooth density
in the volume variable, and a finite-cluster tail estimate extends
convergence over the entire parameter range.
\item In Section~\ref{sec:positive} we connect a finite chain of
circuits inside a closed shield. We change the independent interior
laws by bounded densities until the prescribed integer is their total
mean, after adding the exposed mass. Inversion at that mean gives
a lower bound on the same scale as the upper bound.
\end{enumerate}
The last step is needed even after local uniform convergence. A smooth
nonnegative density can vanish at an isolated point.

\input{spatial}
\input{fourier}
\input{profiles}
\input{positivity}
\appendix
\input{quads}
\input{formal}

\input{references}
\end{document}

%% file: spatial.tex
\section{Preliminaries}\label{sec:inputs}
\subsection{Notation and conventions}
We use Euclidean distance for disks and the maximum norm
$\|\cdot\|$ of the two coordinates in the lattice basis $1,e^{i\pi/3}$
for boxes. Nearest-neighbor steps in this basis are
$\pm(1,0),\pm(0,1),\pm(1,-1)$. The closed box of radius $s$ about
$z$ is $B_s(z)$, abbreviated to $B_s$ at the origin. We write
$\rho=\sup_{z\in\CC}\|z\|$, with value zero for an empty cluster.
We call $\{w:\|w\|=j\}$ the layer of radius $j$.
The symbol $D_s(z)$ refers to a closed Euclidean disk and $D_s=D_s(0)$.
A circuit is a simple polygon of lattice edges. An open circuit has
all its sites open, and an open arm from a site includes that site.

The scales used below have different roles. The real parameter $R$
sets the spatial scale of the near-critical window. In Sections
\ref{sec:fourier} and~\ref{sec:window} we group clusters by dyadic
radius $r\le R$ and vary the radius $t$ of a circuit with the Fourier
frequency $\theta$. Section~\ref{sec:positive} uses a further scale
$\ell$ for circuits whose joint mass we prescribe.

We assume \eqref{eq:source} throughout the proof.
For the spatial limit we take
\begin{equation}\label{eq:window}
 p=p_R=\pc+\lambda_R R^{-3/4},\qquad \lambda_R\to\lambda\in\RR,
 \quad |\lambda_R|\le\Lambda,\qquad R\to\infty .
\end{equation}
Constants implicit in $\lesssim$ and $\asymp$ are uniform in the indicated
ranges. They can depend on $\Lambda$ and on fixed macroscopic cutoffs.
We use Harris's inequality \cite{Harris}, which gives
$\PP(\bigcap_i E_i)\ge\prod_i\PP(E_i)$ for events all increasing
or all decreasing. By the van den Berg--Kesten inequality
\cite{BK}, disjoint occurrence of increasing events has probability
at most the product of their probabilities. We apply this with
vertex-disjoint paths as witnesses. Numbered references to results
in works with an arXiv version listed in the bibliography use that
version's numbering.

\subsection{Four-arm normalization}
At mesh $h=1/R$ the standard near-critical process uses a square to
define its time scale. We first explain how the disk asymptotic
of Du, Gao, Li and Zhuang \cite[Theorem 1.3]{DGLZ} determines the
limit of $h^{-3/4}r(h)$, where $r(h)=h^2/\alpha_4^h(h,1)$.

\begin{lemma}[Square four-arm constant]\label{lem:four}
Let $\alpha_4^h(h,1)$ denote the alternating four-arm probability
from the neighbors of the origin tile to the unit square in the
convention of \cite[equation (1.4)]{GPSnear}. Then
\begin{equation}\label{eq:four}
 \alpha_4^h(h,1)\sim c_4 h^{5/4},\qquad 0<c_4<\infty .
\end{equation}
\end{lemma}
\begin{proof}
In both events the four paths start at neighbors of a single
hexagon \cite[\S\S2.2, 2.4]{DGLZ}. We compare the outer boundaries
as in the ratio argument of \cite[Proposition 4.9, equation (4.28)]{GPS}.
For $U$ equal to the unit disk or square, let $E_U$ be the four-arm
event from that hexagon to $\partial U$ and $E_U(b)$ the corresponding
event from the square of radius $b$ about zero, $10h<b<1/10$.
The inclusion $E_U\subset E_U(b)$ gives
\[
 \PP_{\pc}(E_U)=\PP_{\pc}(E_U(b))\,q_U(b,h),\qquad
 q_U(b,h)=\PP_{\pc}(E_U\mid E_U(b)).
\]
For fixed $b$ the first factors have positive limits by
\cite[Lemma 2.9]{GPS}, arm separation and the Russo--Seymour--Welsh
(RSW) bounds. We need the ratio of the two second factors to be
$1+O(b^\kappa)$ for some $\kappa>0$, uniformly in the mesh.

To see this, couple the explorations from the two boundaries
toward the inner square under the respective conditionings
\cite[Proposition 3.6]{GPS}. Except with probability $O(b^\kappa)$,
each configuration has four alternating arms and no extra disjoint
arm between radii $b$ and $1/2$. On this successful coupling
the explorations induce the same four faces at $b$. These are paths of hexagons of alternating
colors joining consecutive interface endpoints around the square
\cite[\S3]{GPS}. Neighboring interfaces share a hexagon, so the faces
enclose the unexplored component containing zero. The continuation
event inside it asks for arms from the origin's neighbors to the four
faces. The exterior already supplies their extensions to the target.
Thus the two conditional probabilities of continuation agree on
this part of the coupling.

The error must be small relative to the continuation probability,
which itself tends to zero. Couple only the exterior exploration data
first. Even on failure the square of radius $b/2$ has untouched
product law, and continuation requires four arms in it. Denote the
unconditional probability of these arms by $w(h,b)$. By
quasi-multiplicativity $q_U(b,h)\asymp w(h,b)$ in either domain.
Hence the two values of $q_U(b,h)$ differ by at most
$C b^\kappa w(h,b)$, as desired.

The original probability ratio is bounded above and below by
positive constants by RSW and arm separation. For fixed $b$ its
limsup and liminf as $h\downarrow0$ have ratio at most
$1+O(b^\kappa)$. Sending $b\downarrow0$ proves convergence.
The disk asymptotic now gives \eqref{eq:four}, since a bounded
lattice displacement of the disk rim can be absorbed by using
radii $h^{-1}\pm O(1)$ in lattice units.
\end{proof}

\subsection{Near-critical estimates}
It will be convenient to work with the explicit length
$T=|p-\pc|^{-4/3}$, with $T=\infty$ at criticality.

\begin{proposition}[Arm and crossing bounds]\label{prop:arms}
The characteristic length $L(p)$ of \cite[equation (2.3)]{VBKN} satisfies
$L(p)\asymp T$ as $p\to\pc$. For $p$ in \eqref{eq:window}, RSW
bounds hold for both colors up to each fixed multiple of $R$.
For annuli of radii $1\le u<v$ in this range, the probabilities of
one arm and of four alternating arms are comparable to $(u/v)^a$
and $(u/v)^{5/4}$, respectively. A specified site has an open arm to
distance $v$ with probability comparable to $v^{-a}$. The three-
and six-arm probabilities for any polychromatic ordering are bounded
above by $C(u/v)^{1/2}$ and $C(u/v)^{2+\beta}$ for some $\beta>0$.
\end{proposition}
\begin{proof}
The characteristic-length relation of Kesten \cite{KestenScale},
in the form \cite[equation (2.17)]{VBKN}, gives
\[
  1\asymp |p-\pc| L(p)^2\pi_4(L(p))
    \asymp |p-\pc| L(p)^{3/4}
\]
by Lemma~\ref{lem:four}. This is the correlation-length consequence
also noted by Du, Gao, Li and Zhuang \cite[Introduction]{DGLZ}.
Thus $L(p_R)\gtrsim_\Lambda R$. To reach any fixed multiple of $R$
we glue a bounded number of crossings at scales up to $L(p_R)$
using \cite[equation (2.4)]{VBKN} for both colors.

For a fixed arm pattern write $\pi(s)$ for its critical probability
from a fixed admissible inner scale to radius $s$. Near-critical
stability up to $L(p_R)$ is \cite[v1, Theorem 26]{Nolin}. We use the
version \cite[equation (2.10)]{VBKN}, valid up to every fixed
multiple of $L(p_R)$ by taking both parameters there equal to $p_R$.
Thus the arm probability from $u$ to $v$ is comparable to the
critical one, hence to $\pi(v)/\pi(u)$ by quasi-multiplicativity
\cite[v1, Proposition 16, (4.17)]{Nolin},
\cite[equation (2.9)]{VBKN}. Bounded changes of the inner scale
affect the comparison constants only.

For one and four arms the ratios follow from \eqref{eq:source} and
\eqref{eq:four}. Including the starting site in a one-arm event
costs a bounded factor. For three and six arms the exponents are
$2/3$ and $35/12$ \cite{SW}, \cite[v1, Theorem 20]{Nolin}.
To obtain a bound uniform in both radii, take $\beta$ with
$0<\beta<35/12-2$ and let $\gamma$ be $1/2$ or $2+\beta$, respectively.
By the ratio limit \cite[Lemmas 2.5--2.7]{VBKN},
$\pi(2s)/\pi(s)\le2^{-\gamma}$ for all sufficiently large $s$.
Iterating up to the last doubling below $v$ and using monotonicity
on the remaining interval gives $\pi(v)/\pi(u)\le C(u/v)^{\gamma}$.
\end{proof}

\subsection{Macroscopic connections}
A quad is a topological quadrilateral with distinguished opposite
entrance and exit sides. The quad-crossing space records the closed
family of quads crossed by open paths \cite{SS}. We need both the
limit in this topology and its interpretation for disks.

\begin{proposition}[Near-critical limit]\label{prop:quad}
At mesh $h=1/R$ under \eqref{eq:window}, the configurations converge
in the quad-crossing topology on bounded regions to the near-critical
law of \cite{GPSnear} at time $2c_4\lambda$.
\end{proposition}
\begin{proof}
By \eqref{eq:four} the time scale
$r(h)=h^2/\alpha_4^h(h,1)$ is asymptotic to $c_4^{-1}h^{3/4}$.
In the coupling of \cite[Definition 1.2]{GPSnear}, density $p_R$
therefore corresponds to time
\[
 \frac{-\operatorname{sgn}(\lambda_R)
             \log(1-2|\lambda_R|h^{3/4})}{r(h)}
       \longrightarrow 2c_4\lambda.
\]
The factor two comes from the probability of the color to be
changed at criticality. The trajectory convergence and almost
sure continuity at a prescribed time in
\cite[Theorems 9.4 and 9.5, Proposition 9.6]{GPSnear}
allow evaluation along this sequence of times.
\end{proof}

We use the following two pairs of targets in rescaled units.
\begin{enumerate}
\item Two closed disks of common radius $r$ at distinct fixed centers,
with $2r$ less than the distance between the centers.
\item A closed disk of radius $r$ and the region at distance at least
$b$ from its center, with $0<r<b$.
\end{enumerate}
At positive mesh the connection event asks for an open path with
site centers in the two targets at its endpoints. In the limit
let $\Omega$ be the event that some crossed quad has entrance and
exit sides compactly contained in the respective target interiors.

\begin{definition}\label{def:good}
A radius or pair of radii is \emph{good} for the given centers and
limit law if the probability of $\Omega$ is continuous at zero under
the variation $r\mapsto r+t$ in the first case, and
$(r,b)\mapsto(r+t,b-t)$ in the second.
\end{definition}

\begin{proposition}[Connections between targets]\label{lem:disks}
Good choices have full Lebesgue measure. Under an almost surely
convergent coupling in Proposition~\ref{prop:quad}, the discrete
connection indicator for each good choice converges in probability
to $\ind_\Omega$. In particular the connection events have joint
limits for every finite family of good choices.
\end{proposition}

The proof in Appendix~\ref{sec:quads} uses the six-arm bound to
replace paths that return very close to themselves by paths with a
simple limiting arc. This step allows connections whose geometry
depends on the configuration.

\section{The limiting measure on finite masses}\label{sec:moments}
The mass normalization in \cite[\S5.1]{GPS} suggests weighting the
origin cluster by the inverse of its probability to reach distance
$R$. Even a cluster consisting of just the open origin contributes a
mass of order $R^a$ to this measure at $R^{-d}$. For that reason
we seek convergence only on compact
subintervals of $(0,\infty)$. We compute moments after cutting off
the Euclidean radius, following the connection-probability approach
of \cite[Theorem 1.1]{Camia} with both a varying density and an
outer constraint.

\subsection{An arm from a specified site in the scaling window}
\begin{lemma}[Single-site arm probability]\label{lem:source}
For a marked point $z$ in rescaled units let $z_R$ be a site within bounded
lattice distance of $Rz$. Let $A_b(z)$ be the event of an open path from $z_R$
reaching Euclidean distance $\ge bR$ from $Rz$, including its starting site. For
fixed small $b>0$,
\begin{equation}\label{eq:pivot}
R^a\PP_p(A_b(z))
            =c_* b^{-a}(1+O_\Lambda(b^{3/4})+o_R(1)),
\end{equation}
where $c_*$ is the Euclidean constant of \eqref{eq:source}.
\end{lemma}
\begin{proof}
We give a pivotal estimate in the spirit of small-scale arm stability
\cite[Lemma 2.14]{VBKN}. By translation invariance and
sandwiching it suffices to take the starting site to be zero and the
target a circle of radius $D=bR+O(1)$ about zero.
At criticality this has probability $\sim c_* D^{-a}$.
We show that at any density between $\pc$ and $p$ the expected
number of pivotal sites is $O_\Lambda(D^{3/4-a})$. Integrating
Russo's formula \cite{Russo} then gives a change bounded by
$C_\Lambda R^{-3/4}D^{3/4-a}$, as required.

For the starting site the pivotal probability is $O(D^{-a})$ by
the arm from a neighbor. At any other pivotal site we have two open
arms on a successful path and two closed arms on a separating circuit,
up to their respective endpoints. For the latter, close the pivotal
site and trace the exterior interface of the origin cluster. Its
closed neighboring sites contain a simple cycle surrounding zero.

To check that this cycle passes through the pivotal site even near
the circular cutoff, let $y$ be the endpoint of a successful path
when the site is reopened. We can extend the path geometrically to
infinity without meeting any of those closed neighbors beyond $y$.
Indeed let $e=y/|y|$ and let $m_0$ be the maximum projection of a
lattice step onto $e$.
Every neighbor of the original finite cluster has projection strictly below $D+m_0$,
whereas the ray of lattice steps starting from $y$ in a maximizing direction has
projection at least $D+m_0$ from its first new vertex on. Planarity therefore
forces the circuit to use the pivotal.

We separate the possible locations of a pivotal $w$ into dyadic bands.
In a bulk band $k\le |w|<2k$ with $2k\le D/2$ we need four arms to
$k/8$ and disjoint one-arm events from the origin to $k/4$ and
from $4k$ to $D$ (trivial on an empty range). The summed cost is
$\lesssim k^2 k^{-5/4} k^{-a}(k/D)^a=k^{3/4}D^{-a}$.
In the outer bands $|w|\asymp D$ we group sites by dyadic distance
$\ell$ to the cutoff, floored at one. For each site we need an arm
from the origin to a small multiple of $D$, four arms locally to
scale $\ell$, and from there three polychromatic arms to scale $D$.
The latter are the open arm towards the origin and the two portions
of the surrounding closed circuit. Fixed-factor buffers separate
the annuli, with trivial bounds on short ranges. There are $O(D\ell)$
sites, giving a contribution
$O(D\ell\,D^{-a}\ell^{-5/4}(\ell/D)^{1/2})$.
Both dyadic sums are $O(D^{3/4-a})$.
\end{proof}

\subsection{Coupling at a marked site}
For a fixed mark $z$ let $A_{\nu,b}(z)$ denote connection from
$D_\nu(z)$ to distance $b$ in rescaled coordinates. We will replace
the starting site of an arm by a small disk.
The argument uses the circuit method for the incipient infinite
cluster \cite{KestenIIC} and the coupling principle of
\cite[Propositions 3.1, 3.6 and 5.2]{GPS}.

\begin{lemma}[Changing the inner conditioning]\label{lem:coupling}
Suppose $0<\nu<\delta/10$ and $0<\delta<b/10$, with $b$ bounded.
For large $R$ the laws conditioned on $A_b(z)$ and on $A_{\nu,b}(z)$
admit a coupling in which, except with probability
$C(\nu/\delta)^\xi$ for some $\xi>0$, there is a common open
circuit inside $D_\delta(z)$ surrounding $D_\nu(z)$, and the two
configurations agree everywhere outside that circuit.
\end{lemma}
\begin{proof}
In each law an open path must connect the prescribed inner set
to distance $b$. We explore outwards in disjoint concentric blocks
between radii $3\nu$ and $\delta/2$, using a fixed large ratio of
outer to inner radii. All radii in this coupling are rescaled,
and $R$ is large enough that the mesh is much smaller than $\nu$.
The number of blocks is comparable to $\log(\delta/\nu)$ when
the ratio $\delta/\nu$ is large. The constant in the bound
covers bounded ratios.

A block has a search annulus of radii $u,\ell/16$ and a trial
annulus of radii $\ell,2\ell$, with $\ell/u$ large and fixed.
In the search annulus we look for the innermost open surrounding
circuit $\Gamma$. Its identity is determined from within, since
the inner envelope of two surrounding circuits contains a surrounding
circuit. When the search succeeds we reveal $\Gamma$ and its interior.
The conditioning then forces an inward connection to the prescribed
inner set. Given these data the exterior is product percolation
conditioned on an open path from $\Gamma$ to distance $b$.

The purpose of the trial annulus is to remove the dependence on
$\Gamma$. Write $J_\gamma$ for the event that the innermost open
surrounding circuit there is $\gamma$. For the exterior product
measure with $\Gamma$ open, write $C_\Gamma$ for connection
from $\Gamma$ to distance $b$ using only its exterior after
the initial site. Given the search data, the probability of
$J_\gamma$ is
\[
  \frac{\PP_p(J_\gamma\cap C_\Gamma)}
       {\PP_p(C_\Gamma)} .
\]
Here the probabilities use independent colors outside
$\Gamma$, so we may also sample unused independent colors on and
inside it. Any path from $D_{u/2}(z)$ to distance $b$ hits $\Gamma$.
Its segment after the last contact supplies $C_\Gamma$ without any
change to $J_\gamma$. Conversely, the first exterior vertex of
a path witnessing $C_\Gamma$ is in $D_{\ell/8}(z)$. Consequently
\[
 \frac{\PP_p(J_\gamma\cap C_\Gamma)}{\PP_p(C_\Gamma)}
 \ \ge\
 \frac{\PP_p(J_\gamma\cap A_{u/2,b}(z))}{\PP_p(A_{\ell/8,b}(z))}
 \ \ge\
 c\,\frac{\PP_p(J_\gamma\cap A_{u/2,b}(z))}{\PP_p(A_{u/2,b}(z))}.
\]
The last comparison follows by quasi-multiplicativity since
$\ell/u$ is fixed. The right side no longer depends on the search
data. Its sum over $\gamma$ is bounded below by a positive constant.
The existence of a trial circuit is increasing, so conditioning on
$A_{u/2,b}(z)$ can only raise its RSW lower bound.

Whenever both searches succeed we sample the trial identities
jointly, using the common mass above for agreement and coupling the
residual laws arbitrarily. Each residual law includes the possibility
that there is no circuit. On agreement at $\gamma$, both inner sets
are connected to $\gamma$ under their respective conditionings.
The remaining exterior in each law has product distribution conditioned
on $C_\gamma$, so we use identical colors there. Here we use that
$J_\gamma$ is determined on and inside $\gamma$.

After a failed search or trial we complete the two blocks from their
respective conditional laws given the data already sampled. We can
do this without sampling the next block. In particular drawing the
trial identity uses only its conditional probabilities and reveals no
witness for the path to distance $b$. At the next successful search
all earlier data lie strictly inside the new search circuit. This
restores exactly the exterior law used in the displayed comparison,
regardless of the number of earlier failures.

In each marginal the probability that more than one quarter of
the searches fail is exponentially small in the number of blocks.
Indeed the search annuli can be made wide enough to give a very
small failure probability under product measure. These events are
independent before conditioning, and Harris's inequality bounds the
probability of many failures under the increasing conditioning by
the unconditioned probability. We may count potential failures in
all blocks, even those never explored. Outside this exceptional
event at least half the blocks permit a joint trial if no agreement
has occurred. At each such trial the conditional probability of
agreement is bounded below. Successive conditioning gives an
exponential bound on missing every opportunity, hence the claimed
power of $\nu/\delta$.
\end{proof}

\subsection{Separated marks and spatial moments}
Fix $K>0$ such that almost every $\delta<K$ gives a good pair
$(\delta,K)$ at zero. Proposition~\ref{lem:disks} and Fubini's
theorem permit almost every $K$.

\begin{lemma}[Truncated multipoint limit]\label{lem:marks}
For distinct points $z_0=0,z_1,\ldots,z_m$ in the interior of
$D_K$, $m\ge1$, let $G$ denote membership of their approximating
sites in one open cluster. We use the convention of
Lemma~\ref{lem:source} with $z_{0,R}=0$.
Put $G_K=G\cap A_K(0)^c$. There is a function $g_{\lambda,K}$
of the marked points alone such that
\begin{equation}\label{eq:multipoint}
 R^{(m+1)a}\PP_p(G_K)\longrightarrow
 g_{\lambda,K}(z_0,\ldots,z_m).
\end{equation}
\end{lemma}
\begin{proof}
We choose $b$ arbitrarily small so that the disks of radii $2b$
are disjoint and strictly inside $D_K$, and almost every $\nu<b$
is good for $(\nu,b)$ at each mark. The event $G_K$ implies every
$A_b(z_i)$, and these events are independent for large $R$.
We first condition on their intersection.

For $\delta\ll b$ we require good radii for $(\delta,K)$ at zero
and for the disk pairs of radius $\delta$ joining zero to each
other mark. Let $G_\delta'$ require all these pair connections
together with the complement of $A_{\delta,K}(0)$.
Its conditional probability differs from that of $G_K$ by at most
$C_m(\delta/b)^\xi$. Indeed except on that error each marked point
has an open surrounding circuit between $2\delta$ and $b/2$,
by RSW at disjoint scales and Harris under the increasing conditioning.
Each such circuit joins the marked site to any path entering its
inner disk from outside. This gives both the required connections
and the equivalence of the two events of reaching distance $K$.

We now condition on the simultaneous annular events $A_{\nu,b}(z_i)$
instead, for $\nu\ll\delta$ good at all points. The resulting change
in the probability of $G_\delta'$ is at most $C_m(\nu/\delta)^\xi$
by Lemma~\ref{lem:coupling} in the disjoint neighborhoods.
Indeed, on coupling success, all excursions into differing interiors
can be rerouted on the common open circuits. When an endpoint lies
inside one of them the path may start or end on that circuit since
the circuit lies inside the corresponding $\delta$-disk. This also
handles paths passing a third mark.

Under the new conditioning the probability of $G_\delta'$ converges
by Proposition~\ref{lem:disks}, since RSW bounds the denominators
away from zero for fixed scales. Sending $\delta$ and then $\nu$
sufficiently small for a prescribed error proves convergence of
the original conditional probability at fixed $b$.
Write $P_b$ for the probability of the intersection of the $m+1$
site-arm events. By independence and \eqref{eq:pivot},
\[
 R^{(m+1)a}P_b=(c_* b^{-a})^{m+1}
  \bigl(1+O_{m,\Lambda}(b^{3/4})+o_R(1)\bigr).
\]
The factor $b^{-(m+1)a}$ grows as $b\downarrow0$, so a relative
error alone needs care. The left side of \eqref{eq:multipoint} is
bounded independently of $b$ by disjoint arm events at a fixed
fraction of the separations. Replacing $R^{(m+1)a}P_b$ by
$(c_* b^{-a})^{m+1}$ in the product with the conditional probability
therefore incurs an absolute error $O_{m,\Lambda,z}(b^{3/4})+o_R(1)$.
The modified product converges at fixed $b$. Sending $b$ to zero
proves the claim.
\end{proof}

\begin{lemma}[An integrable majorant]\label{lem:major}
For $z_0=0$ and $m$ variable points in a fixed bounded disk,
write $\delta_i=\min_{j\ne i}|z_i-z_j|$. For any assignment to
nearest lattice sites the scaled probability of membership in
one cluster, $R^{(m+1)a}\PP_p(G)$, is bounded by
\begin{equation}\label{eq:major}
 C^{m+1}\prod_{i=0}^m\delta_i^{-a}.
\end{equation}
The integral of this majorant over the $m$ variable points is at
most $C_{K,\Lambda}^m m!$ for a disk of radius $K$.
\end{lemma}
\begin{proof}
When $R\delta_i$ exceeds a fixed large constant, the corresponding site
must have an arm to distance $R\delta_i/10$. The arm events depend on disjoint
sets of sites because cell diameters in lattice units are bounded. For
smaller $R\delta_i$ the trivial bound suffices, even if several cells
have been assigned the same lattice site.

We bound the product by summing
$\prod_{i=0}^m |z_i-z_{f(i)}|^{-a}$ over the $m^{m+1}$ maps of
$\{0,\ldots,m\}$ to itself without fixed points. To integrate over the fixed point $z_0$ as well,
we translate all points together by a vector uniform in a unit-area
disk and enlarge the integration domain to a bounded product domain.
All points are now integrated. In the directed graph of $f$, each
component consists of a cycle with trees feeding it. We integrate
leaves successively. On the cycle we integrate one vertex by
Cauchy--Schwarz and then proceed along the remaining path. The squared
kernel is locally integrable since $2a<2$, including the two-cycle in
which an edge is repeated. Each integration costs at most $C_K$.
Finally $m^{m+1}\le C^m m!$.
\end{proof}

\begin{proposition}[Moment bounds and convergence]\label{prop:moments}
For each $m\ge1$ and $K$ as above,
\begin{equation}\label{eq:factorial}
 R^a\EE_p[(V/R^d)^m\,;\ A_K(0)^c]\le C_{K,\Lambda}^m m!
\end{equation}
and the left side converges to a limit determined by $K,\lambda,m$.
For every $K>0$, even without restricting the cluster radius,
\begin{equation}\label{eq:boxmom}
 \EE_p|\CC\cap B_{KR}|^m\le C_{K,\Lambda}^m m! R^{dm-a}.
\end{equation}
\end{proposition}
\begin{proof}
We expand the moment in \eqref{eq:factorial} over all ordered
$m$-tuples of sites in $D_K$ at mesh $1/R$, counting connectivity
in the plane. Each lattice site has a cell of area
$v_0/R^2$, $v_0=\sqrt{3}/2$. Since $a+2m-dm=(m+1)a$, this gives an
integral of the left side of \eqref{eq:multipoint} times $v_0^{-m}$ over the cell domain.
Its integrand converges almost everywhere by Lemma~\ref{lem:marks},
including the cell-domain indicator since the boundary has area zero.
Lemma~\ref{lem:major} gives the stated bound and permits dominated
convergence. For \eqref{eq:boxmom} we simply restrict the variable
sites to the box and apply the same majorant to $G$.
\end{proof}

\subsection{Removing the cutoff}
The following estimate separates the two length regimes in the
finite-size theory of \cite{BCKS2}. The distinction between a long
arm and a long arm in a finite cluster is crucial when $p>\pc$.

\begin{lemma}[Finite radius tail]\label{lem:radius}
For every $p\in[0,1]$ and $u\ge1$, the following estimate holds
for the box radius $\rho$ and also with $\rho$ replaced by the
Euclidean radius of the cluster,
\begin{equation}\label{eq:radius}
\PP_p(u\le\rho<\infty)\le
 \begin{cases}
 C u^{-a},&1\le u\le T,\\
 C T^{-a}e^{-c u/T},&u\ge T,\ T<\infty.
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
The first bound follows from the one-arm estimate. Away from a neighborhood of
$\pc$ constants for bounded scales are harmless. When $u\ge T$ the cost of the
initial arm to $T/C$ is at most $C T^{-a}$. The remaining events
are supported farther out and are independent of this arm. For
$p<\pc$ a crossing at scale $u$ has probability $O(e^{-c u/T})$ by
\cite[(2.5)]{VBKN}. More precisely a path to distance $u$ crosses one of
boundedly many rectangles in the annulus from $u/4$ to $u$, whose sides are fixed
fractions of $u$, and the short-direction bound applies. For $p>\pc$ a finite
cluster reaching $u$ has an exterior circuit of closed neighbors enclosing it.
Its maximum radius is at least $u$ by convexity of the ball. In one of the dyadic
scales $w\ge u$ it has maximum radius between $w$ and $2w$, forcing a closed
crossing in one of boundedly many rectangles of scale comparable to $w$ outside
distance $w/4$. Indeed take a point of maximum radius and follow the circuit
until leaving a neighborhood of diameter $w/4$ around it, which is necessary
since the circuit surrounds zero. A finite grid near the annulus,
with spacing a small fraction of $w/4$, extracts a short-direction
rectangle crossing. Summing
the same exponential bounds for the closed color proves \eqref{eq:radius}.
Probabilities away from $\pc$ are bounded by comparison with a fixed subcritical
color probability. In particular the left side of \eqref{eq:radius} is always at most
$C u^{-a}$.
\end{proof}

\begin{proposition}[Limiting mass measure]\label{prop:vague}
Under \eqref{eq:window}, the measures on $(0,\infty)$ defined by
\[
\mu_R(dv)=R^a\,\PP_p(V/R^d\in dv,\ 0<V<\infty)
\]
converge vaguely to a locally finite measure $\mu_\lambda$
depending only on $\lambda$.
\end{proposition}
\begin{proof}
First restrict to $A_K(0)^c$ and multiply by $v$.
Proposition~\ref{prop:moments} gives convergence of all moments
of these finite measures, including order zero, and bounds the
moment of order $m$ by $C_{K,\Lambda}^{m+1}(m+1)!$. The resulting
uniform exponential moment gives tightness on $[0,\infty)$ and
uniqueness of the subsequential limit. For a continuous function
$g$ compactly supported in $(0,\infty)$ we can integrate $g(v)/v$
against the weighted measures, obtaining convergence for $g$ against
the unweighted restrictions.

The integral against $\mu_R$ differs from this restricted integral
by at most $C\|g\|_\infty K^{-a}$, by Lemma~\ref{lem:radius}
at $u=KR$ for the Euclidean radius. Both integrals exclude infinite
clusters. As arbitrarily large admissible $K$ are available, the
Cauchy criterion gives convergence against $g$ with a limit
independent of the approximating sequence. The same bound and
\eqref{eq:factorial} give local boundedness, so these limits define the
claimed measure.
\end{proof}

%% file: fourier.tex
\section{Fourier decay on a radius shell}\label{sec:fourier}
For the rest of the proof we work with the box radius $\rho$.
For a dyadic integer $1\le r\le R$ let $S_r$ denote either of the
following events, called an ordinary and a terminal shell respectively,
\[
  \{r\le\rho<2r\}
  \qquad\text{or}\qquad
  \{r\le\rho<\infty\}.
\]
Both exclude the infinite cluster. We use the restricted mass
function and its Fourier transform
\[
 w_r(n)=\PP_p(S_r,V=n),\qquad
 \phi_r(\theta)=\sum_{n=1}^{\infty}w_r(n)e^{i\theta n}
              =\int_{S_r\cap\{0<V<\infty\}}e^{i\theta V}\,d\PP_p .
\]
\begin{proposition}\label{prop:fourier}
Uniformly for $p$ as in~\eqref{eq:window}, there are $C,c>0$ depending
only on $\Lambda$ such that
\begin{equation}\label{eq:decay}
 |\phi_r(\theta)|\le C r^{-a}\exp(-c r|\theta|^{1/d}),
 \qquad -\pi\le\theta\le\pi .
\end{equation}
\end{proposition}

The factor $r^{-a}$ is the cost of reaching the shell. To obtain the
additional decay we use the good-box method of J\'arai
\cite{Jarai} and van den Berg and Conijn
\cite[Lemmas 9--10 and (28)--(29)]{VC}. In the square-bond model
the latter authors already separate independent masses inside attached
circuits to control concentration on macroscopic intervals.
Here the box size depends on the Fourier frequency. Two features of
the argument are essential. The change in mass under a central
resampling is bounded both above and below with positive probability.
Also, we use different information in counting attached circuits and
in conditioning for Fourier inversion.

\subsection{Many attached circuits}\label{sec:grid}
For integers $t\ge t_0$ with $r/t$ large, our grid consists of all
boxes $B_t(z)$ centered in $(3t\mathbb Z)^2$ and contained in
$\{w:r/8\le\|w\|\le7r/8\}$. In each box having an open circuit around
$z$ in $t/2\le\|w-z\|\le t$ we select the outermost such circuit.
It is \emph{attached} if it belongs to $\CC$. We denote by $N_{\mathrm{att}}$
the number of attached circuits.

\begin{lemma}[Number of attachments]\label{lem:attach}
There are positive constants $t_0,C_0,c,c',C$ depending only on
$\Lambda$ such that for $t\ge t_0$ and $r/t\ge C_0$, on either type of shell,
\begin{equation}\label{eq:attachments}
\PP_p(S_r,\ N_{\mathrm{att}}<c r/t)\le C r^{-a}e^{-c'r/t}.
\end{equation}
\end{lemma}
\begin{proof}
A path from zero to layer $r$ first reaches layer $3r/4$ on one of
four sides. Up to this hit it contains a crossing in the first
coordinate direction of
\[
 Q=[r/4,r/2]\times[-3r/4,3r/4]
\]
or one of the three analogous rectangles obtained by interchanging
coordinates or reversing both signs. These are lattice symmetries.
The dyadic choice of $r$ makes the endpoints integral. We work in
$Q$ and show that, except on an event of probability $Ce^{-c'r/t}$
determined outside $B_{r/10}$, every open crossing cluster has
at least $cr/t$ selected circuits joined to it by open paths outside
$B_{r/10}$. The joins may extend above $Q$. On $S_r$ an arm from
zero to layer $\lfloor r/10\rfloor$ is also necessary. This independent
event has probability $O(r^{-a})$, giving~\eqref{eq:attachments}.

\smallskip
\noindent\textit{Choosing crossings.}
Trimming a crossing yields a simple open left-right path $\eta$
in $Q$ meeting its vertical sides just at the endpoints. Extending
the horizontal sides outwards half a lattice step in the second
coordinate makes $\eta$ a crosscut. We call $\eta$ a \emph{lower
representative} if no distinct such open crossing lies in its closed
lower region and touches $\eta$.
This property is determined by sites on and below $\eta$ in $Q$. Every open cluster in $Q$
crossing left-right has a representative obtained by minimizing the area below
the crossing within that cluster, noting that a touching open crossing would be
in the same cluster.

Two distinct representatives are vertex-disjoint. Otherwise one of
them has an excursion strictly below the other between consecutive
contacts, or a lower initial or final segment ending at a side.
In the first case replacing the segment between contacts by this
simple excursion gives a touching crossing strictly reducing the
lower area. In the second case the same replacement runs from the
side to the first contact, or from the last contact to a side.
There are no interior contacts along a replacement arc, and planarity
ensures intersections occur at vertices. This contradicts the defining
property of the upper path. Consequently BK gives
\[
 \PP_p(\text{at least $j$ representatives})\le (1-c_0)^j .
\]
Indeed a closed top-bottom crossing has probability at least $c_0>0$
by RSW and blocks an open left-right crossing. The rectangles in
lattice coordinates are Euclidean parallelograms of fixed shape,
so RSW applies by gluing. The expected number of representatives
is therefore bounded uniformly.

\smallskip
\noindent\textit{Independent strips.}
Conditionally on a deterministic $\eta$ being a representative, the
sites strictly above it and those above the top of $Q$ remain independent
with density $p$. We choose first coordinates $x_i$ in $3t\mathbb Z$
across the middle half of the width, spaced $60t$ apart.
There are $\gtrsim r/t$ such choices. At each we take a highest
vertex $v_i$ of $\eta$ in the strip $|x-x_i|\le2t$ and denote its
height by $y_i$. Such a vertex exists because steps have first
coordinate at most one. Let $z_i$ have first coordinate $x_i$ and
second coordinate the smallest multiple of $3t$ at least $y_i+2t$.
The box $B_t(z_i)$ is wholly above $\eta$ since in its columns
it lies above all path vertices and the upward vertical rays
miss all edges there. For $r/t$ large it belongs to our grid.

\input{strips}

Even when the maximum is attained at a single site, there is a
uniformly positive probability of an attachment above $v_i$ in the
wider strip $|x-x_i|\le20t$. To see this, temporarily use independent
colors in the entire strip as in Figure~\ref{fig:strips}. We require
an open circuit around $v_i$ between box radii $9t,11t$, a smaller
open circuit around $z_i$ in the prescribed annulus, and a connection
from inside the smaller to beyond the larger. These events can all
be imposed inside $B_{16t}(v_i)$. For example we can use slightly
narrower circuit annuli
and a long open rectangle crossing from the center column of the smaller box to
first coordinate $(v_i)_1+14t$ in a band of height $t/4$ centered vertically at
$z_i$. The starting tile is inside the small circuit, the end outside the large
one and both circuits are hit. RSW and Harris give a fixed positive probability.
The large circuit must intersect $\eta$ because it surrounds $v_i$ and the
endpoints of $\eta$ are farther away. The small circuit lies entirely in the
upper region, and the joined open path from it to $\eta$, stopped at first
contact, stays strictly above $\eta$ until that contact. In fact the wider strip
is away from the vertical sides, and passage to the lower region there requires
crossing $\eta$. Thus the full-strip event implies an attachment
using only the independent upper sites with the vertices of $\eta$
declared open. Replacing the small circuit by the outermost in the
box preserves attachment, since the connection runs from inside
that circuit to outside the box. All sites used lie outside $B_{r/10}$.

Different strips use disjoint sets of sites. Given $\eta$ is a
representative, a binomial lower-tail bound therefore gives
probability at most $C e^{-c'r/t}$ of fewer than $cr/t$ attachments.
Summing over $\eta$ costs at most the bounded expected number of
representatives. This proves~\eqref{eq:attachments}.
\end{proof}

\enlargethispage{-0.5\baselineskip}
\subsection{A uniform phase gap inside a single circuit}\label{sec:gap}
We now translate the center of a $t$-box to zero. For any deterministic
possible circuit $\Gamma$ surrounding zero in its prescribed annulus,
we regard $\Gamma$ as open and give the sites strictly inside it
independent states of density $p$. We denote by $X$ the number of
these sites connected to $\Gamma$ by an open path.

\begin{lemma}[Central resampling]\label{lem:resample}
For $t_0\le t\le R$ and every such $\Gamma$, there is a coupling of
$X$ and $X'\le X$ in which the law of $X'$ is dominated by $C$ times
the law of $X$, and
\begin{align}
 \PP(\beta_- t^d\le X-X'\le\beta_+ t^d)&\ge c,\label{eq:gapmass}\\
 \EE(X-X')&\le C t^d .\label{eq:change}
\end{align}
Here $c,C>0$ and $0<\beta_-<\beta_+<\infty$ depend only on $\Lambda$.
\end{lemma}
\begin{proof}
The configurations agree outside $B_{t/4}$. Inside this box the
first has product law and the second that law conditioned on a
closed circuit surrounding zero in $t/8\le\|w\|\le t/4$. Harris's
inequality gives stochastic domination, so we may couple the second
below the first \cite{Strassen}. Its density is bounded by RSW.
For its connected mass $X'$, no vertex of $B_{t/20}$ contributes.

In full-plane product percolation consider the count $Z$ of sites in
$B_{t/20}$ having an open arm to distance $3t$ from themselves.
Then $\EE Z\asymp t^{2-a}$ by Proposition~\ref{prop:arms}. For
a pair of distinct sites at distance $s$, two disjoint arms to
$s/4$ are necessary, with probability at most $C(1+s)^{-2a}$.
Summing this estimate and adding the diagonal gives
$\EE Z^2\le C t^{4-2a}$. The second moment inequality yields
$\PP(Z\ge\beta_- t^d)\ge c$ for some $\beta_->0$.
Each such arm hits $\Gamma$ before reaching its target. The path up
to first contact uses only the interior and ends on the forced
circuit. All these vertices therefore contribute to $X-X'$.

An irregular boundary may have large attached mass, so we estimate
the change in mass. For a site counted only in $X$, an open path
to its first contact with $\Gamma$ must visit $B_{t/4}$, since
otherwise the path survives in the second configuration.
Its portion strictly before contact thus visits the central box and
also a site at distance at least $t/2-1$ from the center. One of these is at
distance at least $t/10$ from its starting point for $t$ large. This gives a
necessary arm in the independent interior sites. Its probability is
$O(t^{-a})$ by comparison with full-plane product percolation.
Summing over $O(t^2)$ sites gives \eqref{eq:change}. Markov's inequality
with $\beta_+$ sufficiently large gives \eqref{eq:gapmass}.
\end{proof}

\begin{lemma}[Frequency selection]\label{lem:gap}
For sufficiently small fixed $\alpha>0$ and $0<|\theta|\le\pi$ define
\[
 t(\theta)=
 \begin{cases}
  \lfloor\alpha|\theta|^{-1/d}\rfloor,
       & |\theta|\le(\alpha/(2t_0))^d,\\
  t_0,&|\theta|>(\alpha/(2t_0))^d .
 \end{cases}
\]
Then $t(\theta)\asymp|\theta|^{-1/d}$ and, whenever $t=t(\theta)\le R$,
for every allowed $\Gamma$ at this scale,
\begin{equation}\label{eq:gap}
 |\EE e^{i\theta X}|\le1-c_1
\end{equation}
with $c_1>0$ uniform in $\theta,t,\Gamma$. Both $c_1$ and the
comparison constants may depend on the fixed $\alpha,t_0,\Lambda$.
\end{lemma}
\begin{proof}
We take $\beta_+\alpha^d<\pi$. In the first range
$(\alpha/2)^d\le|\theta|t^d\le\alpha^d$. Thus on the event in
\eqref{eq:gapmass} the absolute phase difference is bounded away from
zero and lies below $\pi$. Consequently
$\EE|e^{i\theta X}-e^{i\theta X'}|^2$ has a uniform positive lower
bound. Subtracting $\EE e^{i\theta X}$ from each exponential and
using domination from Lemma~\ref{lem:resample} bounds the same
expectation above by $2(1+C)(1-|\EE e^{i\theta X}|^2)$.

In the second range $t=t_0$ is fixed. Two consecutive values of $X$
have uniformly positive probability, by opening all interior sites
or all except the center. Indeed each other site can follow a
lattice ray away from the origin to its first contact with $\Gamma$.
There are boundedly many sites and $p$ stays away from zero and one
for $R$ large. For independent copies the squared difference of the
exponentials therefore has expectation bounded below throughout this
frequency range, including $\pi$.
\end{proof}

\subsection{Conditioning on the exterior}\label{sec:exterior}
\begin{proof}[Proof of Proposition~\ref{prop:fourier}]
At $\theta=0$ the result follows from \eqref{eq:radius}.
Otherwise take $t=t(\theta)$ as in Lemma~\ref{lem:gap}.
If $r/t$ is bounded, \eqref{eq:radius} suffices again after increasing
the constant. For larger $r/t$ we use the grid of
Section~\ref{sec:grid}.

Our conditioning here differs from the one used to count attachments.
We reveal the outermost circuit in each successful grid box and all
sites except those strictly inside one of these circuits. In a box
without such a circuit this reveals the entire box. We need the
unexamined interiors to retain mutually independent product laws.

For a fixed circuit $\Gamma$, the event that it is the outermost open
circuit in its box depends only on the sites on and outside $\Gamma$.
Indeed, once $\Gamma$ is open, a surrounding circuit strictly outside
it rules it out. A competing circuit that runs both inside and outside
also leaves an exterior excursion which, together with arcs of $\Gamma$,
enlarges the enclosed region. To see this, trace the exterior boundary
of the union of the two interiors, keeping the simple surrounding
cycle at a pinch. Conversely, an enlarging excursion provides a
competitor using only the excursion and $\Gamma$. Thus no site strictly
inside $\Gamma$ needs to be examined. The boxes have disjoint sites.

Both $S_r$ and the set of attached circuits are determined by this
exterior information. Paths between exterior sites may be rerouted
around any hidden interior using the known
open circuit, with no loss of connectivity. Zero and the layers of radii $r$ and $2r$ are
outside every box. On a terminal shell the same rerouting preserves
finiteness. Indeed the hidden sites
lie in a finite union of finite sets, so unbounded reach can be
detected by exterior connections to arbitrarily distant layers. On $S_r$ the
mass $V$ is therefore a known finite integer plus the sum of the independent
$X$'s in attached circuits, and no other hidden sites contribute.
Taking conditional expectations first, then applying
Lemmas~\ref{lem:gap} and~\ref{lem:attach} with $\PP_p(S_r)\lesssim r^{-a}$,
gives
\[
|\phi_r(\theta)|\le \EE_p[\ind_{S_r}(1-c_1)^{N_{\mathrm{att}}}]
                            \lesssim r^{-a} e^{-c_2 r/t},
\]
proving \eqref{eq:decay}.
\end{proof}

%% file: strips.tex
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=4.75mm,y=4.75mm,font=\small,line join=round,line cap=round]
\begin{scope}
 \fill[black!6] (0,0) rectangle (10,9);
 \foreach \x in {2,5,8}{
   \fill[openpath!10] (\x-.85,0) rectangle (\x+.85,9);
   \draw[openpath!60,dashed] (\x-.85,0)--(\x-.85,9) (\x+.85,0)--(\x+.85,9);
   \draw[ink!50,dotted] (\x,0)--(\x,9);
 }
 \draw[ink] (0,0) rectangle (10,9);
 \draw[ink,line width=1.1pt] (0,4)--(1,3.8)--(1.7,4.9)--(2,5.1)--(2.5,4.3)
 --(3,3.4)--(4.4,2.7)--(5.1,3.2)--(5.6,2.8)--(6.6,4.1)
 --(7.5,4.5)--(8,5.6)--(8.7,5.2)--(9,4.7)--(10,4.8);
 \foreach \x/\y in {2/5.1,5/3.2,8/5.6}{
   \draw[openpath,thick] (\x-.25,\y+.5) rectangle (\x+.25,\y+1);
 }
 \node[anchor=north west] at (.1,9) {$Q$};
 \node at (3.4,4.3) {$\eta$};
 \node at (5,1) {$x_i$};
 \node at (5,-.85) {Crossing and strips};
\end{scope}
\begin{scope}[shift={(12,0)}]
 \draw[densely dashed,ink!60] (0,0) rectangle (10,9);
 \draw[ink,line width=1.1pt] (0,2.6)--(1.7,2.1)--(3.2,3.3)--(4.4,4.3)
 --(5,3.8)--(6.2,2.9)--(8,3.5)--(10,2.7);
 \fill[ink] (4.4,4.3) circle (2pt);
 \node[below] at (4.4,4.1) {$v_i$};
 \node at (9,2.2) {$\eta$};
 \draw[ink!60] (4.35,5) rectangle (5.35,6);
 \draw[openpath,line width=.9pt] (4.52,5.12)--(4.45,5.7)--(4.78,5.89)
 --(5.18,5.79)--(5.26,5.35)--(5,5.14)--cycle;
 \draw[openpath,line width=1pt] (1,1.3)--(1.4,7.4)--(3.1,7.7)
 --(6.1,7.5)--(7.8,7.8)--(7.6,3)--(7.8,1)--(4.5,1.22)--cycle;
 \draw[openpath,thick] (4.85,5.5)--(6,5.42)--(7.1,5.6)--(9.2,5.48);
 \fill[openpath] (4.85,5.5) circle (1.3pt);
 \draw[ink,thin] (3.2,6.45)--(4.35,6);
 \node at (2.9,6.85) {$B_t(z_i)$};
 \node at (5,-.85) {Two surrounding circuits};
\end{scope}
\end{tikzpicture}
\caption{A strip above a lower representative, shown schematically in
lattice coordinates. The small box above the peak is unexamined.
The large circuit crosses $\eta$ and is joined to the small circuit
by a horizontal crossing. Only the portion up to first contact with
$\eta$ is needed for the attachment.}
\label{fig:strips}
\end{figure}

%% file: profiles.tex
\section{Local limits for the mass}\label{sec:window}
\subsection{Inversion and interpolation}\label{sec:interp}
For each shell write $M=r^d$. Proposition~\ref{prop:fourier}
gives a difference bound on the natural mass scale $M$.
We need extra decay when $n$ greatly exceeds $M$, since small
shells will otherwise give the largest upper bounds. The device
is a discrete Landau--Kolmogorov inequality, cf.~\cite{Ditzian}.
We include the half-line argument to retain the restriction to
large indices.

\begin{lemma}[Discrete interpolation]\label{lem:interp}
For a bounded sequence $f$ on the integers $\ge n$ let
$\mathcal D_i=\sup_{m\ge n}|\Delta^i f(m)|$. For each integer $j\ge1$,
\begin{equation}\label{eq:interp}
 \mathcal D_j\le C_j \mathcal D_0^{1/(j+1)}\mathcal D_{j+1}^{j/(j+1)} .
\end{equation}
\end{lemma}
\begin{proof}
Successive summation gives, for integers $b\ge0$ and $m\ge n$,
\[
 f(m+b)=\sum_{i=0}^j\binom bi\Delta^i f(m)
                  +O_j(b^{j+1}\mathcal D_{j+1}).
\]
The $j$th difference at $b=0$ with integer step $h_0\ge1$ uses
$b=0,h_0,\ldots,jh_0$. The terms of degree below $j$ vanish and
the leading term gives $h_0^j\Delta^j f(m)$. Consequently
\[
  \mathcal D_j\lesssim_j h_0^{-j}\mathcal D_0+h_0 \mathcal D_{j+1}.
\]
Taking $h_0$ comparable to $(\mathcal D_0/\mathcal D_{j+1})^{1/(j+1)}$ gives
\eqref{eq:interp} if the ratio is at least one, and $\mathcal D_j\le2^j\mathcal D_0$
suffices otherwise. If $\mathcal D_{j+1}=0$ we send $h_0$ to infinity.
\end{proof}

\begin{corollary}[Shell differences]\label{cor:shell}
Let $p$ and the dyadic radius $1\le r\le R$ be as in
Proposition~\ref{prop:fourier}, and put $M=r^d$. For fixed difference
and decay orders the bounds are uniform in this range, with constants
depending on $\Lambda$ and, for the conditional estimate below, the
tail constants in \eqref{eq:shelltail}. For either type of shell and
all integers $j\ge0$,
\begin{equation}\label{eq:inversion}
 \sup_n|\Delta^j w_r(n)|\le C_j r^{-a}M^{-1-j}.
\end{equation}
For an ordinary shell and each $\varpi>0$ we have the stronger estimate
\begin{equation}\label{eq:shell}
 |\Delta^j w_r(n)|\le C_{j,\varpi}r^{-a}M^{-1-j}
                 \min\{1,(M/n)^\varpi\},\qquad n\ge1 .
\end{equation}
The latter also holds for a terminal shell provided that for all
integers $k\ge1$,
\begin{equation}\label{eq:shelltail}
 \sum_{m\ge n}w_r(m)\le C_k r^{-a}(M/n)^k,\qquad n\ge M.
\end{equation}
\end{corollary}
\begin{proof}
Fourier inversion on the integers converts the difference to the
multiplier $(e^{-i\theta}-1)^j$. By \eqref{eq:decay},
\[
 \sup_n|\Delta^j w_r(n)|\le C r^{-a}
 \int_0^\pi\theta^j e^{-cr\theta^{1/d}}\,d\theta
 \le C_j r^{-a}M^{-1-j}.
\]
An ordinary shell satisfies \eqref{eq:shelltail} by Markov's inequality and
\eqref{eq:boxmom} at spatial scale $r$, since
$|p-\pc|r^{3/4}\le\Lambda$. For bounded $r$ the constant can be
enlarged using $V\le |B_{2r}|$ on this shell.

Now suppose \eqref{eq:shelltail} holds. Write $G=C_1r^{-a}M^{-2}$ for
the first-difference bound. If $w_r(m)=z>0$ at $m\ge n$, at least
$z/(2G)$ consecutive terms starting at $m$ are at least $z/2$,
counting the initial term. Thus $z^2/(4G)$ is bounded by the
left side of \eqref{eq:shelltail}, giving
\begin{equation}\label{eq:atom}
 \sup_{m\ge n}w_r(m)\le C_k r^{-a}M^{-1}(M/n)^{k/2}.
\end{equation}
This proves the assertion for $j=0$. For $j\ge1$ we apply
Lemma~\ref{lem:interp} to \eqref{eq:atom} and \eqref{eq:inversion} at
order $j+1$, choosing $k\ge2(j+1)\varpi$.
\end{proof}

\subsection{Compact scaling windows}
\begin{proposition}[Local limit and scaling]\label{prop:local}
The measure $\mu_\lambda$ in Proposition~\ref{prop:vague} has a smooth
density $f_\lambda$ on $(0,\infty)$. For every integer $j\ge0$
and every sequence in \eqref{eq:window},
\begin{equation}\label{eq:local}
 R^{a+d(1+j)}\Delta^j q_p(\lfloor vR^d\rfloor)
 \longrightarrow \partial_v^j f_\lambda(v)
\end{equation}
locally uniformly in $v>0$. The limits are jointly continuous in
$(\lambda,v)$ and the approximation with $p=\pc+\lambda R^{-3/4}$
is uniform on compact subsets of $\RR\times(0,\infty)$. Moreover,
\begin{equation}\label{eq:scale}
 f_\lambda(v)=v^{-1-\zeta}f_{\lambda v^\sigma}(1).
\end{equation}
\end{proposition}
\begin{proof}
We partition the event of positive finite radius using all dyadic
$1\le r\le R$, with a terminal shell at the largest such $r$ only.
Radius zero contributes to $q_p$ only at $n=1$. For $n/R^d$ in
a compact subinterval of $(0,\infty)$, the smaller shells in
\eqref{eq:shell} contribute terms bounded by
$C n^{-\varpi}(r^d)^{\varpi-1-j-\zeta}$. Taking $\varpi>1+j+\zeta$ makes this
a growing geometric sequence. On the last shell it suffices to
use \eqref{eq:inversion}. Adding gives
\begin{equation}\label{eq:localbound}
 |\Delta^j q_p(n)|\lesssim R^{-a-d(1+j)} .
\end{equation}

On the grid $v=n/R^d$, let $U_j$ interpolate
$R^{a+d(1+j)}\Delta^j q_p(n)$ linearly. Keeping $p$ fixed along
that grid, the slope on any mesh interval is $U_{j+1}$ at its
left endpoint. The bounds \eqref{eq:localbound} for successive orders
therefore give local boundedness and equicontinuity. Every subsequence
has a further subsequence converging locally uniformly for all $j$.
By Riemann sums against compactly supported continuous functions
and Proposition~\ref{prop:vague}, the zeroth limit is the density
of $\mu_\lambda$. Integrating the slopes identifies each successive
limit with the derivative of the previous one. Thus the limits
are unique, proving \eqref{eq:local}.

For joint continuity, given $(\lambda_i,v_i)\to(\lambda,v)$ we
approximate the derivative of order $j$ at $(\lambda_i,v_i)$ by
the left side of \eqref{eq:local} with this parameter, at some
$R_i\ge i$ with error at most $1/i$. The result for varying
sequences gives convergence at $(\lambda,v)$. Compactness then
gives the claimed uniformity. Finally we may apply the zeroth-order
limit at mass $n=\lfloor vR^d\rfloor$ with spatial scale $n^{1/d}$
instead of $R$. The parameter becomes
$(p-\pc)n^\sigma\to\lambda v^\sigma$, and converting between the
two powers of the spatial scale gives \eqref{eq:scale}.
\end{proof}

\subsection{Control outside compact windows}
The last shell extends past the scale of the RSW estimates.
Here we combine the finite-cluster tail with moments in larger
boxes, as suggested by finite-size scaling \cite{BCKS2}.

\begin{lemma}[Moments beyond the characteristic scale]\label{lem:wide}
For $p\ne\pc$ sufficiently close to $\pc$, every integer $k\ge1$
and every real $K\ge1$,
\begin{equation}\label{eq:largemoment}
 \EE_p|\CC\cap B_{KT}|^k\le C_k T^{-a}K^{2k}T^{dk}.
\end{equation}
Consequently \eqref{eq:shelltail} holds for the terminal shell at the
largest dyadic $r\le T$.
\end{lemma}
\begin{proof}
We repeat the integration in Lemma~\ref{lem:major}, truncating the
arm radii at $T$. In coordinates scaled by $T$ the majorant is now
a constant times $\prod_{i=0}^k(1\wedge\delta_i)^{-a}$, where the
nearest distances include the fixed point at zero. We translate all
points together by a vector uniform in a disk of radius $K$.
Each leaf or cycle integral is at most $C K^2$ by local integrability
and Cauchy--Schwarz. Dividing by the translation area $\pi K^2$
leaves $O_k(K^{2k})$ as required.

For $n\ge T^d$ we take $K=(n/T^d)^{1/4}$. According as the radius
exceeds $KT$ or stays within that box, Lemma~\ref{lem:radius} and
Markov's inequality applied to \eqref{eq:largemoment} give
\[
 \PP_p(n\le V<\infty)
   \lesssim_k T^{-a}\{e^{-cK}+(T^d/n)^{k/2}\}.
\]
Choosing $k$ arbitrarily large gives \eqref{eq:shelltail} since $r\asymp T$.
The range $r^d\le n<T^d$ follows from the radius bound alone.
\end{proof}

\begin{proposition}[Weighted bound]\label{prop:weighted}
For each integer $j\ge0$ and $H\ge0$,
\begin{equation}\label{eq:weighted}
 n^{1+\zeta+j}|\Delta^j q_p(n)|
 \le C_{j,H}(1+|p-\pc|n^\sigma)^{-H},
 \qquad n\ge2,\quad 0\le p\le1 .
\end{equation}
\end{proposition}
\begin{proof}
For $p$ sufficiently close to $\pc$ with $p\ne\pc$, we take
$R=T$ and $|\lambda_R|=1$. Corollary~\ref{cor:shell} and
Lemma~\ref{lem:wide} give \eqref{eq:shell} on every shell including
the terminal one. At criticality we may sum over all ordinary shells.
If $n\le T^d$, splitting at $r^d=n$ yields two geometric sums,
both $O(n^{-1-\zeta-j})$ for $\varpi>1+j+\zeta$. If $n\ge T^d$ the
normalized bound is $C_{j,\varpi}(T^d/n)^{\varpi-1-j-\zeta}$. As
$|p-\pc|n^\sigma=(n/T^d)^\sigma$, taking $\varpi>1+j+\zeta+\sigma H$ suffices. For $p$ bounded away from $\pc$,
\eqref{eq:radius} gives exponential decay in $\sqrt n$ for each of the
$j+1$ point masses in the difference, since any finite cluster
of volume at least $n$ has radius $\gtrsim\sqrt n$ for large $n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:diff}]
Set $F_j(x)=\partial_v^j f_x(1)$ and $F=F_0$.
Proposition~\ref{prop:local} with $R=n^{1/d}$ gives
\eqref{eq:differences} on compact scaling windows. Equation~\eqref{eq:scale}
gives \eqref{eq:derivatives} and, by varying $v$ with $\lambda=1$ or $-1$,
smoothness of $F$ off zero. Passing to the limit at fixed $x$
in Proposition~\ref{prop:weighted} gives rapid decay of every $F_j$. Applying that
bound with weight exponent $H+1$ bounds the weighted errors on
$|x_n(p)|>A$ by $C_{j,H+1}/(1+A)$. Letting $A$ tend to infinity
proves \eqref{eq:differences}.
\end{proof}

\begin{corollary}[Critical tail limit]\label{cor:tail}
We have $\lim_{n\to\infty} n^\zeta\PP_{\pc}(V\ge n)=F(0)/\zeta$.
\end{corollary}
\begin{proof}
At criticality $q_{\pc}(n)=(F(0)+o(1))n^{-1-\zeta}$ by
\eqref{eq:differences}. Equation~\eqref{eq:source} excludes an infinite
cluster at the origin. Summing and comparing with the integral
of $v^{-1-\zeta}$ gives the result.
\end{proof}

%% file: positivity.tex
\section{Strict positivity at a prescribed mass}\label{sec:positive}
Even if a continuous density has support throughout the positive
half-line, it may vanish at a prescribed mass. We establish
positivity directly at the lattice scale.

\begin{proposition}[A local lower bound]\label{prop:positive}
For each $x\in\RR$, if $p=\pc+xR^{-3/4}$ and $n=\lfloor R^d\rfloor$,
then
\[
 \liminf_{R\to\infty}R^{a+d}\PP_p(V=n)>0 .
\]
\end{proposition}

The idea is to arrange a chain of connected circuits, using the
independent interiors as in \cite{VC}. Exposing the exterior leaves
an adjustable contribution to the total mass from each circuit.
We change the laws of these contributions until the desired mass
is exactly the mean. This gives a local central limit estimate for
a sum of independent, generally nonidentical variables. We will need
many summands, but their number can stay fixed as $R$ tends to infinity.

\subsection{Two estimates uniform in the circuit}\label{sec:inside}
In this subsection $\ell$ is a large integer with
$|p-\pc|\ell^{3/4}\le1$. All constants in the crossing, arm and moment
bounds up to a fixed multiple of $\ell$ can thus be taken independent
of $x$. In Lemmas~\ref{lem:large} and~\ref{lem:envelope}
we apply the estimates of Section~\ref{sec:fourier} with
$R=\ell$ and $\Lambda=1$. Suppose $\Gamma$ is a simple circuit surrounding zero in the
box annulus $\ell/2\le\|w\|\le\ell$. We force $\Gamma$ open and
give its strict interior independent site states with density $p$.
As in Lemma~\ref{lem:resample}, $X$ counts interior sites connected
to $\Gamma$. Let $Y=X/\ell^d$.

\begin{lemma}[Large interior masses]\label{lem:large}
For each fixed $B>0$, uniformly over $\Gamma$ and sufficiently large $\ell$,
\begin{equation}\label{eq:largemass}
 \PP(Y\ge B)\ge c(B)>0 .
\end{equation}
\end{lemma}
\begin{proof}
For a large fixed integer $m$ set $t=\lfloor\ell/(100m)\rfloor$.
Inside $B_{\ell/10}$ we place $m^2$ disjoint boxes of radius $t$
on a square array of spacing $6t$. In full-plane product percolation
we require a surrounding open circuit between radii $t/2$ and $t$
in each box, with at least $c_0t^d$ sites in its central box of
radius $t/20$ having open arms to distance $3t$ from themselves.
These increasing events each have probability bounded below by
RSW and the second moment calculation in Lemma~\ref{lem:resample}.

We also require open crossings between neighboring boxes, from
within radius $t/4$ of one center to within that radius of the
other, and a crossing starting inside one circuit and extending
beyond $B_\ell$. RSW gives lower bounds depending only on $m$,
and Harris gives a positive lower bound for the intersection.
All the counted sites connect to $\Gamma$, by stopping each path
at first contact. The total is at least
$c_0 m^2 t^d\gtrsim m^{2-d}\ell^d$, which exceeds $B\ell^d$ for
a suitable $m$ since $d<2$.
\end{proof}

\begin{lemma}[Uniform frequency bounds]\label{lem:envelope}
The characteristic function $\phi(u)=\EE e^{iuY}$ satisfies
for $|u|\le\pi\ell^d$,
\begin{equation}\label{eq:envelope}
 |\phi(u)|\le 1-c\min(u^2,1),\qquad
 |\phi(u)|\le C e^{-c|u|^{1/d}}
\end{equation}
with absolute constants $c,C>0$.
\end{lemma}
\begin{proof}
First fix $\beta_-,\beta_+$ from Lemma~\ref{lem:resample} at scale
$\ell$ and then $u_0>0$ with $u_0\beta_+<\pi$.
That lemma gives a second variable $Y'$ of dominated law with
$\PP(\beta_-\le Y-Y'\le\beta_+)\ge c$. On this event, for
$|u|\le u_0$, the squared distance between the two exponentials
is at least $c' u^2$. The variance argument of
Lemma~\ref{lem:gap} gives the first bound in this range, and increasing
$C$ gives the second.

For $u_0\le|u|\le\pi\ell^d$ we use $\theta=u/\ell^d$ and
$t=t(\theta)$ from Lemma~\ref{lem:gap}. With $u_0$ fixed we choose
$\alpha$ small enough that $\alpha u_0^{-1/d}\le10^{-5}$ and
$\beta_+\alpha^d<\pi$, then take the corresponding $c_1$ in
\eqref{eq:gap}. Thus $t\le\ell/10^5$ once $\ell$ is large,
since $t_0$ is fixed. We have
$t\asymp|\theta|^{-1/d}$, and the characteristic function at
frequency $\theta$ of the interior mass of any admissible
$t$-circuit has modulus at most $1-c_1$.

We now place disjoint strips against $\Gamma$. For integer columns
$x_i$ in $[-\ell/10,\ell/10]$ spaced $60t$ apart we choose a vertex
$v_i$ of $\Gamma$ of lowest positive height $y_i$ within $2t$ of
each column. Such vertices exist because $\Gamma$ surrounds zero,
and $y_i\ge\ell/2$. The box of radius $t$ about $z_i=(x_i,y_i-3t)$
is strictly inside $\Gamma$. In these columns a vertical segment
from the box down to the horizontal axis misses all circuit edges,
by the minimality of $y_i$ in a wider strip and the unit step bound.

Inside the strip of radius $20t$ about column $x_i$, the small box
has a uniformly positive probability of an open surrounding circuit
in its prescribed annulus attached to $\Gamma$. Indeed we can reflect
the argument of Figure~\ref{fig:strips} in the sense of placing the
box below the selected vertex. Under full-plane product measure
we also require an open circuit around $v_i$ between radii $9t,11t$
and a connection from inside the small circuit to outside the
larger one. The larger one meets $\Gamma$, which passes through
$v_i$ and extends outside the larger box. Stopping at first contact
with $\Gamma$ gives the desired path in the strict interior up to
its endpoint. Attachment persists for the outermost small circuit.

These events are independent across strips. For the conditional
expectation we expose just the outermost small circuits and all
sites outside their interiors as in Section~\ref{sec:exterior}.
The number $N_{\mathrm{att}}$ of small circuits attached to $\Gamma$ is determined
by this information and dominates the number of successes in the
strips. Consequently
\[
 |\phi(u)|\le\EE(1-c_1)^{N_{\mathrm{att}}}
 \le e^{-c_2\ell/t}\le e^{-c_3|u|^{1/d}} .
\]
This gives the envelope and a uniform gap for $|u|\ge u_0$.
\end{proof}

\subsection{Joining the circuits without revealing the interiors}
For $k\ge2$ and $A\ge1$ put
\[
 \ell=\left\lfloor R/(Ak)^{1/d}\right\rfloor .
\]
For each $x$ with $k$ sufficiently large, $|p-\pc|\ell^{3/4}\le1$.
We first derive estimates independent of $A$ and $k$ under this
condition. Then we choose a large absolute $A$, a sufficiently
large fixed $k$ depending on $x$, and finally let $R$ grow.
In this order $n/\ell^d=(1+o(1))Ak$.

As in Figure~\ref{fig:shield}, let $w_i=(8i\ell,0)$ for $1\le i\le k$
and $w_0=0$. Define $E$ by the following requirements.
\begin{itemize}
\item Each $B_\ell(w_i)$, $1\le i\le k$, has a surrounding open
circuit between radii $\ell/2$ and $\ell$. Each consecutive pair
of boxes has two such circuits joined by an open path in the
rectangle between the centers enlarged by $2\ell$ in both
directions. The origin is joined to a circuit of the first box
within the analogous rectangle from $w_0$ to $w_1$.
\item A closed shield surrounds the system inside
$[-6\ell,(8k+6)\ell]\times[-6\ell,6\ell]$. We require horizontal
closed crossings in the strips of heights $[4\ell,6\ell]$ and
$[-6\ell,-4\ell]$, built from crossings of rectangles of width
$4\ell$ spaced by $2\ell$ and vertical crossings in their overlaps.
We also require vertical closed crossings from $-6\ell$ to $6\ell$
in the two end strips of width $2\ell$.
\end{itemize}
By planarity the closed crossings trap the entire central strip
containing the open construction. The $O(k)$ decreasing requirements
are supported disjointly from all increasing ones. Each requirement
has support of diameter $O(\ell)$, and each patch of radius $\ell$
meets only a bounded number of supports, uniformly in $k$.

\begin{lemma}[Shielded chain]\label{lem:chain}
Let $\Gamma_i$ be the outermost annular circuits when present
and let $\mathcal R$ be the information outside their strict
interiors, including the circuits. Then $E$ is $\mathcal R$-measurable,
\begin{equation}\label{eq:chain}
 \PP_p(E)\ge c^k\ell^{-a}
\end{equation}
for an absolute $c>0$, and on $E$,
\[
 V=W+\sum_{i=1}^k X_i<\infty .
\]
Here $W$ is the $\mathcal R$-measurable mass in the exterior and on
the circuits. Given $\mathcal R$ the $X_i$ are independent with the
interior laws of Section~\ref{sec:inside} for the respective circuits.
\end{lemma}
\input{shield}
\begin{proof}
A joining path between any two allowed circuits can be restricted
to a join between the outermost ones, because the boxes are disjoint
and the joining rectangle contains both in full. Excursions into
hidden interiors can be rerouted on the open circuits. The same
holds for the path from zero. The exterior determination and
product-law argument of Section~\ref{sec:exterior} thus applies,
and the shield ensures finiteness.

Each open requirement except the connection from zero has probability
bounded below by RSW and Harris. For that connection we require an
open arm from zero to distance $\ell$, a surrounding open circuit
between radii $\ell/2,\ell$ about zero, one around $w_1$, and a
horizontal crossing starting and ending within radius $\ell/4$ of
the two centers. The lower bound is $c\ell^{-a}$ by
Proposition~\ref{prop:arms}. The closed requirements have constant
lower bounds by RSW. Harris applied separately to each color, then
independence between the supports, proves \eqref{eq:chain}.
\end{proof}

\subsection{Fourth moments after conditioning}
A deterministic boundary can be very irregular. We only need a
moment bound after averaging over exterior configurations on $E$.

\begin{lemma}[Conditional moment bounds]\label{lem:fourth}
For an absolute $C$,
\begin{equation}\label{eq:fourth}
 \EE_p\left[W/\ell^d+\sum_{i=1}^k(X_i/\ell^d)^4
                                  \ \middle|\ E\right]\le Ck .
\end{equation}
Thus with conditional probability at least $1/2$ given $E$,
\begin{equation}\label{eq:typical}
 W/\ell^d+\sum_{i=1}^k\EE_p[Y_i^4\mid\mathcal R]\le2Ck,
 \qquad Y_i=X_i/\ell^d .
\end{equation}
\end{lemma}
\begin{proof}
Outside $B_{\ell/10}$ we cover the shield rectangle by $O(k)$
patches of radius at most $\ell/100$, each at distance at least
$\ell/20$ from zero. Any site in such a patch belonging to $\CC$
has an arm to distance $\ell/100$ from itself. The number $Z$ of
sites in a patch with such a local arm has unconditional fourth
moment at most $C\ell^{4d}$. Indeed we expand the moment and require
disjoint arms to small fractions of nearest-neighbor distances capped
at $\ell/200$, as in Lemma~\ref{lem:major} without including the origin.
If only one distinct site occurs, a single arm suffices.

Let $E'$ retain all requirements of $E$ except the connection
from zero and those whose supports meet the local arm events.
Only a bounded number have been dropped. The same product lower
bound as in Lemma~\ref{lem:chain} gives
$\PP_p(E)\ge c\ell^{-a}\PP_p(E')$.
The necessary arm from zero to $\ell/1000$ is independent of
$E'$ and the local arm events, whose supports are mutually
disjoint from this small neighborhood of zero. It has probability
$O(\ell^{-a})$. Thus for the cluster count $Z_{\CC}$ in the patch,
\[
 \EE_p[Z_{\CC}^4\ind_E]
 \le C\ell^{-a}\PP_p(E')\EE_p Z^4
 \le C'\ell^{4d}\PP_p(E).
\]
Inside $B_{\ell/10}$ we include the origin when expanding the
fourth moment. The necessary disjoint arm events now lie in
$B_{\ell/2}$ and give an unconditional bound $C\ell^{4d-a}$
by Lemma~\ref{lem:major}. They are independent of all retained
requirements after dropping the connection from zero. Dividing by
the same lower bound gives $C'\ell^{4d}$ again.

Each $X_i$ is bounded by the cluster count in its box, covered by
boundedly many patches. Summing these fourth moments, and the
first moments for the full shield rectangle, gives \eqref{eq:fourth}.
Conditional expectation followed by Markov's inequality gives
\eqref{eq:typical}.
\end{proof}

\subsection{Exact lattice mass by adjusting the means}
Fix exterior data on $E$ satisfying \eqref{eq:typical}. All laws below
are conditional on these data. We leave one summand unchanged to
supply integrable Fourier decay over the full lattice frequency range.

\begin{lemma}[Local limit at an adjusted mean]\label{lem:adjust}
There is an absolute $A$ such that for sufficiently large $k$ and
then sufficiently large $R$, a product law $\mathsf Q$ for the $Y_i$ exists,
of density at most $C_A^k$ relative to their original product law,
with $\EE_{\mathsf Q}\sum_i X_i=n-W$. Writing
$s^2=\sum_i\operatorname{Var}_{\mathsf Q}(Y_i)$, we have $s^2\asymp_A k$ and
\begin{equation}\label{eq:adjusted}
 \ell^d \mathsf Q\Big(\sum_i X_i=n-W\Big)
      =\frac{1+o_k(1)}{\sqrt{2\pi}\,s}
\end{equation}
uniformly over the indicated exterior configurations.
\end{lemma}
\begin{proof}
By H\"older's inequality and \eqref{eq:typical}, we can fix $A$ large
enough in terms of $C$ that
$W/\ell^d+\sum_i\EE Y_i\le Ak/2$.
For $i\ge2$ we mix the original law of $Y_i$ with its conditional
law given $Y_i\ge4A$, assigning the latter weight $\omega\in[0,1/2]$.
Each density relative to the original lies between $1/2$ and a
constant $C_A$ by Lemma~\ref{lem:large}. At $\omega=1/2$ the
total normalized mean including $W/\ell^d$ is at least
$2A(k-1)>n/\ell^d$ for large $k$ and then large $R$.
Continuity gives a common $\omega$ for which the desired mean holds.

Under this product law $\mathsf Q$ put $\mu_i=\EE_{\mathsf Q}Y_i$. We claim
\begin{equation}\label{eq:variance}
 ck\le s^2\le C'_A k,\qquad
 \sum_i\EE_{\mathsf Q}|Y_i-\mu_i|^4\le C'_A k.
\end{equation}
The upper bounds follow from \eqref{eq:typical} and the density bounds.
Each mixture retains at least half the gap in Lemma~\ref{lem:envelope}
by the triangle inequality. The real part of its centered characteristic
function is at least $1-u^2\operatorname{Var}_{\mathsf Q}(Y_i)/2$.
Comparing these bounds near zero gives the lower variance estimate.

Fourier inversion at the exact mean yields
\[
 \ell^d \mathsf Q\Big(\sum_i X_i=n-W\Big)
 =\frac1{2\pi}\int_{-\pi\ell^d}^{\pi\ell^d}
      \prod_i\EE_{\mathsf Q} e^{iu(Y_i-\mu_i)}\,du .
\]
With $u=z/s$ and $z$ bounded the product tends to $e^{-z^2/2}$
by the Lyapunov central limit theorem, since the fourth-moment sum
in \eqref{eq:variance} divided by $s^4$ tends uniformly to zero.
For $|u|\le1$ the absolute value of the product is at most
$\exp(-cku^2)\le\exp(-c'z^2)$ by the uniform characteristic gap.
For $1\le |u|\le\pi\ell^d$ the factors with $i\ge2$ together give
a bound $e^{-c(k-1)}$. The remaining factor has the integrable
envelope in \eqref{eq:envelope} because its law was unchanged. Even
after multiplication by $s$ this part of the integral tends to
zero. Dominated convergence on the first part gives \eqref{eq:adjusted}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:positive}]
We fix $A$ as in Lemma~\ref{lem:adjust}, then $k$ sufficiently
large for that lemma and the scale restriction for $x$. For each
exterior configuration in \eqref{eq:typical}, returning from $\mathsf Q$ to
the original laws reduces our lower bound by at most $C_A^k$.
By Lemmas~\ref{lem:chain}, \ref{lem:fourth} and~\ref{lem:adjust},
\[
 \PP_p(V=n)\ge \tfrac12 c^k\ell^{-a}
                      \frac{C_A^{-k} c'}{\ell^d\sqrt k}.
\]
As $\ell/R$ tends to a fixed positive number, the assertion follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Propositions~\ref{prop:local} and~\ref{prop:positive} give
$F(x)=f_x(1)>0$ for every $x$. Theorem~\ref{thm:diff} at $j=0$
gives the weighted convergence and continuity of $F$, and
\eqref{eq:scale} gives smoothness on the two open half-lines.
Continuity and positivity give a positive minimum on each compact
interval, hence relative convergence there. Finally
Corollary~\ref{cor:tail} identifies $c_V=F(0)/\zeta$.
\end{proof}

%% file: shield.tex
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=3.12mm,y=3.12mm,line cap=round,line join=round]
\fill[ink!8] (-6,-6) rectangle (30,-4);
\fill[ink!8] (-6,4) rectangle (30,6);
\fill[ink!8] (-6,-4) rectangle (-4,4);
\fill[ink!8] (28,-4) rectangle (30,4);
\draw[ink!50,thin] (-6,-6) rectangle (30,6);
\draw[ink!50,thin] (-4,-4) rectangle (28,4);
\draw[ink,line width=1.15pt] plot[smooth cycle,tension=.38] coordinates
{(-5,5) (-2,4.7) (4,5.25) (8,4.85) (13,5.5) (18,4.85) (22,5.32)
 (27,4.58) (29,5.28) (28.6,2) (29.4,-1) (28.85,-5) (24,-4.75)
 (18,-5.19) (11,-4.69) (6,-5.34) (1,-4.8) (-5,-5.15) (-4.65,-2) (-5.35,1)};
\foreach \x/\i in {8/1,16/2,24/3}{
 \begin{scope}[shift={(\x,0)}]
 \draw[ink!65,densely dashed] (-1,-1) rectangle (1,1);
 \filldraw[draw=openpath,fill=openpath!19,line width=1.15pt]
   (-.81,-.32)--(-.68,.64)--(.41,.89)--(.89,.46)--(.72,-.74)--(-.38,-.88)--cycle;
 \node[font=\small] at (0,2.1) {$\Gamma_{\i}$};
 \node[font=\small] at (0,-2.3) {$X_{\i}$};
 \end{scope}}
\fill[ink] (0,0) circle (.18);
\node[below] at (0,-.05) {$0$};
\draw[openpath,line width=1.15pt] (0,0)--(2,.68)--(4,-.48)--(5,.35)--(7.21,-.19)
 (8.85,.19)--(11,.86)--(12,-.14)--(14,.46)--(15.23,0)
 (16.76,-.48)--(18,.72)--(20,-.35)--(21,.33)--(23.23,0);
\draw[<->,thin,ink] (8,-3.45)--node[midway,fill=white,inner sep=.8pt] {\small $8\ell$} (16,-3.45);
\end{tikzpicture}
\caption{A chain with $k=3$ in lattice coordinates. The dark closed
circuit lies in the shaded strips. Open connections join the origin
and the three annular circuits. After the exterior is revealed, the
interior contributions $X_i$ remain independent.}
\label{fig:shield}
\end{figure}

%% file: quads.tex
\section{Connections between macroscopic targets}\label{sec:quads}
We prove Proposition~\ref{lem:disks}. For antecedents involving
crossings and connections see \cite[Lemma 2.9]{GPS},
\cite[Lemma 2.5]{GPSmst} and \cite[Lemma 3.4]{Yao}. The last
treats connections in a rectangle in subcritical scaling. Here we
need interior targets for parameters approaching from either side.

A fixed quad being crossed is a closed condition. Existence of a
crossed quad with both end sides compactly inside prescribed open
targets is an open condition, since it asks that the closed set
of crossed quads meet an open set of quads \cite[\S1.3]{SS},
\cite[\S2]{GPS}. In the discrete model an open path of hexagonal
tiles through a quad between its two end sides and away from the
lateral sides gives a crossing. Conversely a discrete crossing
with both end sides strictly within the targets gives a connecting
path at sufficiently small mesh. The latter conclusion holds with
the same mesh threshold on a sufficiently small neighborhood of
each such quad.

\subsection{Local shortcuts}\label{sec:six}
We work with Euclidean distance in a fixed compact box, allowing
an enlargement by one. The key is to prevent a macroscopic excursion
that doubles back very close to itself from forcing a self-contact
in a limiting arc.

\begin{lemma}[Local shortcuts]\label{lem:shortcut}
Consider all simple open lattice paths between the two targets in
the enlarged box. On any such path let $x,y$ be vertices at distance
at most $\delta$ from one another, both at distance at least
$\gamma>0$ from the targets, whose intervening subpath has diameter
larger than $b_0$. For fixed $s\ll b_0,\gamma$ and then
$\delta\ll s$, except on an event of probability $O_s(\delta^\beta)$
for small enough mesh, every such pair can be joined by an open path
in the ball of radius $s$ about $x$. The constants may depend on the box.
\end{lemma}
\begin{proof}
Let $z$ be a nearest point to $x$ on a grid of mesh $\delta$.
We take a hexagonal graph ball of sites centered near $z$, of radius rounded so that the
union of its tiles contains the Euclidean disk of radius $s/4$ about $z$ and is
contained in the disk of radius $3s/4$. Its union of tiles is a topological disk.
If the two vertices are not connected in this ball of sites, they have four
disjoint open arms in the annulus from $10\delta$ to $s/8$.
Two come from the preceding and following pieces of the path,
and two from the ends of the intervening subpath which travels
outside the ball. We trim off the common starts $x,y$.

There must also be two disjoint closed arms. We mark the tiles
of the open component of $x$ in the graph ball. The interfaces
between marked and unmarked tiles are disjoint polygonal loops or arcs ending at
the boundary, since three tiles meet at an interior corner. The unmarked
neighbors across such edges are closed. A short generic polygonal connector
between the centers of $x,y$ crosses the interfaces an odd number of times, in
total. Loops give no odd contribution since both sites have open paths to the
boundary (in their own components), disjoint from the interfaces. Some
boundary-to-boundary arc therefore has odd parity. Following
the centers of its closed neighbors gives a closed-site walk
with endpoints within a tile diameter of the boundary. Consecutive distinct neighbors are adjacent. The
deformation from the interface to this walk stays in the closed tiles and does
not pass over either site center. It preserves the parity of intersection with
the connector, the end adjustments being near the boundary. Indeed, follow the interface and return along the walk, joining
their ends by the short adjustments. The resulting loop contracts
along the deformation in the complement of both centers. Its winding
numbers about the centers are therefore equal, so its intersection
number with the connector is even. The end adjustments miss the connector. We erase loops of the walk. Any erased loop has winding
zero about each of $x,y$, since
both can reach the outside of the ball avoiding these closed tiles, extending
through a free boundary edge. The remaining simple path of closed sites still meets
the short connector, so gives the two required arms. Thus a polychromatic six-arm
event occurs around $z$. By Proposition~\ref{prop:arms} its
probability is $O_s(\delta^{2+\beta})$. Summing over
$O(\delta^{-2})$ grid points proves the bound.
\end{proof}

\subsection{Uniform simplification on many scales}\label{sec:many}
For a simple path $P$ let $N_b(P)$ be the maximum number of disjoint
ordered vertex intervals with images of diameter at least $b$.

\begin{lemma}[Multiscale simplification]\label{lem:simple}
Let $\gamma>0$ be small relative to the target separation and
$\epsilon>0$. Put $b_j=2^{-j}$ and $a_j=b_j/16$ for $j\ge1$.
There are constants $M_j,\delta_j>0$ and deterministic
$J(h)\to\infty$ such that with probability at least $1-\epsilon$
for small $h$, every connection in the original box admits a simple
open path $P$ in the enlarged box satisfying, for $j\le J(h)$,
\begin{enumerate}
\item $N_{a_j}(P)\le M_j$,
\item any two vertices at distance at least $2\gamma$ from both
targets and within $\delta_j/2$ of each other delimit a subarc
of diameter at most $2b_j$.
\end{enumerate}
\end{lemma}
\begin{proof}
For fixed $b>0$, $N_b$ is bounded with arbitrarily high probability
simultaneously for all simple open paths in the enlarged box.
Indeed each interval supplies a crossing of one of finitely many
annuli of radii $b/8,b/4$ on a grid of spacing $b/32$. Many intervals
give many vertex-disjoint crossings of one annulus, an event of
exponentially small probability by BK and the RSW lower bound on
a blocking closed circuit.

We choose $M_j$ at $b=a_j$ by this bound, then recursively choose
$s_j$ and $\delta_j$ satisfying
\[
M_j s_j \le 2^{-j-12}\min(1,\gamma,b_j,\delta_1,\ldots,\delta_{j-1}),
       \qquad 0<\delta_j<s_j/100.
\]
After fixing $s_j$ we take $\delta_j$ small enough to apply
Lemma~\ref{lem:shortcut} with $b_0=b_j$. We require the probability of violating either
$N_{a_j}(P)\le M_j$ or the shortcut conclusion at scale $j$ to be
at most $2^{-j}\epsilon$, uniformly over the paths under consideration. All these properties hold simultaneously for
$1\le j\le J(h)$ with probability at least $1-\epsilon$, where
$J(h)\to\infty$ sufficiently slowly by diagonalization. We can
also ensure $h\ll\delta_{J(h)}$.

Starting from a simple open path in the initial box, we shorten it
at step $j$ whenever two vertices at distance at least $\gamma$ from
both targets are at mutual distance at most $\delta_j$ and their
intervening subpath has diameter larger than $b_j$.
We replace that portion by the path from Lemma~\ref{lem:shortcut}
and erase loops, retaining the endpoints of the whole
path. Each such operation strictly decreases $N_{a_j}$. In the old deleted
portion strictly between the two vertices there were at least three disjoint
intervals of diameter $\ge a_j$, by the diameter condition and small mesh (cut at
successive distances, leaving one step between intervals). In the new path,
intervals wholly in the retained prefix or suffix transport back as disjoint
intervals there. At most two disjoint intervals of the required diameter can be
of any other kind, since the entire inserted portion has diameter $<a_j$. Each
must straddle a junction. Loop erasure only deletes vertices from the
concatenated ordered list, so this argument also covers a shortcut that touches
other portions of the path. Consequently step $j$ stops after at most $M_j$
operations.

Each operation gives a nondecreasing map of the surviving ordered vertices into
the old ordered vertices, moving points by at most $2s_j$.
Indeed we use the original indices on the old portions and map
inserted vertices to the start of the replaced
portion before restricting to the retained subsequence. Total displacements are
summable and below one, so every path stays in the enlarged box. After step $i$
the sum of all later displacements is less than $\min(\gamma,b_i,\delta_i)/10$.
If the second assertion failed on the final path at index $i$,
the nondecreasing maps would pull the pair back to a violation
at the end of step $i$. The bound on displacements ensures both
the distance conditions and the required diameter there.
\end{proof}

\subsection{Limit arcs and passage to crossed quads}\label{sec:limit}
\begin{lemma}[Passage to a limit arc]\label{lem:arc}
Consider a converging sequence of configurations as $h\downarrow0$
with paths satisfying Lemma~\ref{lem:simple} between the targets.
For $\gamma$ small enough that the $5\gamma$-neighborhoods of the
targets are disjoint, the limiting configuration satisfies $\Omega$
for those enlarged targets.
\end{lemma}
\begin{proof}
We trim each path between its last visit to the
$3\gamma$-neighborhood of the first target and its first subsequent
visit to the $3\gamma$-neighborhood of the second.
For $h<\gamma$ all retained vertices have distance at least
$2\gamma$ from both original targets, and the endpoints lie inside
the $4\gamma$-enlargements.

We parametrize the trimmed polygonal paths to get a uniformly
convergent subsequence. For every $j\le J(h)$ we mark the first
vertex and then greedily mark the next vertex at distance at least
$a_j$ from the preceding mark until this is impossible.
There are at most $2M_j+2$ marks, using the disjoint intervals
from alternate pairs. At each mark we pause for $2^{-j}/(2M_j+2)$
time units. We add continuous traversal in one unit of time and
normalize to
$[0,1]$. For fixed $j$ and sufficiently small mesh every subarc of diameter
$>4a_j$ contains in its interior the full pause of at least one such mark, hence
takes at least $2^{-j-1}/(2M_j+2)$ time. This gives the equicontinuity needed for
subsequential compactness.

The limiting continuous path is injective modulo pauses. Indeed equal values at
two times imply that between them the diameter is $\le 2b_i$ for each fixed $i$,
by Lemma~\ref{lem:simple} with vertex rounding and passage to the
limit. Thus that interval is constant. Collapsing each maximal
constant interval gives a compact connected separable metrizable
linear order with two distinct endpoints, hence an interval.
The image is therefore a Jordan arc with endpoints inside the
$5\gamma$-enlargements.

By the planar arc form of the Schoenflies theorem
\cite[Chapters 10--11]{Moise}, a homeomorphism of the plane
straightens this arc to $[0,1]\times\{0\}$. A thin rectangle along this segment
can be shortened slightly at both ends so that the entrance and
exit sides lie strictly inside the corresponding enlarged target
images. The approximating paths run from before to after the
rectangle and stay away from its lateral sides. Pulling it back
gives a single quad crossed by every sufficiently late path on
this subsequence. Closedness of the crossing condition gives the
required limiting event.
\end{proof}

\subsection{Passage to probabilities}
\begin{proof}[Proof of Proposition~\ref{lem:disks}]
The probability of $\Omega$ is monotone in the variation in
Definition~\ref{def:good} and Borel by the open-set description.
Its discontinuities in one variable are at most countable. For
the two-variable case we apply Fubini along lines $(r+t,b-t)$,
giving full measure in both cases.

In an almost surely converging coupling let $E_h$ be the discrete
event. Openness with margins gives
$\ind_\Omega\le\liminf\ind_{E_h}$ pointwise on convergence.
Conversely, writing $\Omega_{5\gamma}$ for the limiting event with
enlarged targets, we claim that
\[
 \limsup_{h\downarrow0}\PP(E_h\setminus\Omega_{5\gamma})=0.
\]
For connection to a prescribed outer radius the path can be
stopped at its first exit, so it lies in a fixed box. For two disks
we first restrict to a large box with arbitrarily small uniform
probability of error. Outside a box containing both targets we
use disjoint scales with an open surrounding circuit when the
parameter is at least $1/2$, or a closed one when it is below $1/2$.
Comparison with critical RSW and independence give such a circuit
with probability tending to one as the box grows. In the first
case excursions can be rerouted, and in the second they are impossible.

In this fixed box, whenever $E_h$ and the high-probability event
of Lemma~\ref{lem:simple} hold along a subsequence,
Lemma~\ref{lem:arc} implies $\Omega_{5\gamma}$. Hence the limsup
in the claim is bounded by the error of restricting to the box
plus $\epsilon$, both arbitrarily small. Letting $\gamma$ decrease
to zero now gives convergence in probability at each good choice
of radii. A union bound gives the joint statement.
\end{proof}

%% file: formal.tex
\section*{Declarations}
\declaration{Formal verification and availability}
The written proof uses \eqref{eq:source} to fix the mass scale.
In the archived Lean proof \cite{Archive} this normalization is
derived internally. The lemma
\href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/KiwiLean/R404/RingRoughMeanInputs.lean#L19-L26}{\texttt{arm\_inputs}}
takes the disk estimate from the
\href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/KiwiLean/R398/HalfRingResult.lean#L15-L27}{formal proof of the one-arm law}
of \cite{OneArm}, using conformal charts, the two marked crossing
estimates and boundary connections proved in the development.
It then takes the limit in the disk estimate to obtain the constant
in \eqref{eq:source}.

The formal proof also constructs joint laws of rectangle crossings
and reduces the problem to connections between interior squares.
The final theorem therefore assumes neither a one-arm law nor an
external scaling limit. The written derivation in
Sections~\ref{sec:inputs}--\ref{sec:positive} and
Appendix~\ref{sec:quads} follows a different route. The formal proof
does not certify that derivation. A replay on 2 January 2027
compiled all 4,372 modules listed below and ran \texttt{leanchecker}
on the two final modules. It took 3 hours and 45 minutes with serial compilation.

The two final statements lie in the namespace
\texttt{KiwiLean.R404.Triangular}. The first,
\href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/KiwiLean/R404/Dec30NearCriticalProfile.lean}{\texttt{nearCritical\_profile}},
asserts the existence of a unique positive critical tail constant $c_V$
and a family $(F_j)_{j\ge0}$ with the continuity, decay, positivity
of $F_0$, smoothness of $F_0$ off zero, normalization and derivative
identity in the two theorems. For each integer $j\ge0$, real $H\ge0$ and $\epsilon>0$,
the weighted errors in \eqref{eq:numbers} and~\eqref{eq:differences}
are at most $\epsilon$ for all sufficiently large $n$, with a
threshold independent of $p\in[0,1]$. The relative estimate holds
on every compact set of scaling parameters. The model uses extended
cardinality for $V$. At criticality,
\href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/KiwiLean/R404/Dec30CriticalTail.lean}{\texttt{critical\_limit\_iff}}
identifies the finite-cluster tail limit with the unrestricted one
by almost sure finiteness.

The statements are at revision \texttt{a2cbd60fc492} of the
repository archived in \cite{Archive}.
Both use only \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. The \href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/R404-SCOPE.md}{reproduction instructions}
specify Lean~4.35.0 with the pinned Mathlib dependencies. The full
check covers 4,244 project modules and 128 auxiliary topology modules.

To accommodate Hexagon's file limits, the project sources are stored
as JSON data indexed by \path{anc/formalization/sources.json}. Running
\texttt{python3 anc/replay.py} from the extracted ZIP's root directory
automatically reconstructs the original source files, verifies their
SHA-256 checksums and replays the proofs.
The script downloads and checks the pinned Schoenflies sources separately.

The file \path{anc/chronology.json} contains the earlier proof, its companion notes
and the GitHub record of the merge of 14~December 2026
(commit \texttt{4b3ab876ed}).

\Needspace{18\baselineskip}
\provenance
This paper adapts the proof in my archive~\cite{Archive}, whose mathematical
texts are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

I asked small swarms of AI agents to identify open problems in
mathematics and try to solve them. OpenAI's GPT-6.3 and GPT-6.2 Astra
agents did most of the work on the proofs, formalized the results in
Lean and drafted and revised the manuscript. I credit the agents with
all the key new ideas. Anthropic's Claude Fable 5.2
reviewed the arguments and the exposition.

I am an MSc student in mathematics and am not affiliated with any
research group. This topic is outside my area of expertise, and I do
not understand most of the arguments in this paper. Nevertheless, I
had independent agents check the arguments line by line and later
had them formalize the theorems in Lean, so I believe that what I present is correct.

Other models helped maintain the repository. \par\smallskip
An earlier draft of this paper appeared in version~4.0.0 of the archive on 31 December 2026 (\doiref{10.5281/zenodo.25844374}).

\funding
I received no external funding for this work and have no competing
interests to declare.\par